\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage[nameinlink,capitalise]{cleveref}

\setlist[enumerate]{leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{main}{Theorem}
\crefname{main}{Theorem}{Theorems}
\crefname{conjecture}{Conjecture}{Conjectures}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ones}{\mathbf{1}}
\newcommand{\bd}{d}
\newcommand{\Mc}{M_{\mathrm{cost}}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\src}[1]{\texttt{#1}}

\hypersetup{pdftitle={Below Three-Halves for Half-Integral Weighted 2-Edge-Connected Spanning Subgraphs},pdfauthor={James Kurz}}

\title{\textbf{Below Three-Halves for Half-Integral Weighted\\ 2-Edge-Connected Spanning Subgraphs}}
\author{James Kurz\thanks{Independent Researcher. \texttt{james.kurz@gmail.com}. ORCID \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. DOI \href{https://doi.org/10.5281/zenodo.25736458}{10.5281/zenodo.25736458}. Licensed under CC BY 4.0.}}
\date{28 December 2026}

\begin{document}
\maketitle
\begin{abstract}
\noindent
We give a deterministic polynomial-time algorithm that rounds any feasible half-integral point of the cut relaxation for weighted 2-edge-connected spanning subgraphs within a factor of $126/85\approx1.48235$ for rational costs. Each input edge may be bought once. The bound improves on de Azevedo's $5/3$ for general half-integral points and on the $3/2$ of Fu, Klein and Koh for those without unit edges. We allow arbitrary degrees, including an odd number of half edges at a vertex.

For any nonnegative costs, a distribution keeps every unit edge and omits each half edge with probability exactly $22/85$. The proof compares two adjacent edges for deletion in a cubic graph. When a cut obstructs one choice, we show that the other leaves room for an extra saving. Combined with the estimates of Hommelsheim and Kollenberg, the algorithm gives a factor of $630/337$ for general points when positive costs vary by at most a factor of two.

We also improve Legault's uniform cover bound for 3-edge-connected cubic graphs from $7/9$ to $(117-3\sqrt{57})/122$. For half-integral subtour points built from four classes of pieces along nested four-edge cuts and unit paths, we obtain simple 2-vertex-connected spanning subgraphs within the sharp factor $4/3$.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the weighted 2-edge-connected spanning subgraph problem (2-ECSS) we are given a graph $G=(V,E)$ with costs $c\ge0$ and look for a cheapest set of edges $H\subseteq E$ such that $(V,H)$ is connected and has no bridge. Every edge can be bought at most once. The natural relaxation is the cut linear program
\begin{equation}\label{eq:lp}
\min\ c^\top x\quad\text{subject to}\quad x(\delta(S))\ge 2\ \ (\emptyset\ne S\subsetneq V),\qquad 0\le x_e\le 1\ \ (e\in E).
\end{equation}
Jain's iterative rounding \cite{Jain} loses a factor $2$ against \eqref{eq:lp}, and for arbitrary costs we know of no better factor against this relaxation.

This paper is about the half-integral points of \eqref{eq:lp}, the vectors $x\in\{0,\frac12,1\}^E$ that satisfy all constraints. We write $U=\{e:x_e=1\}$ for the \emph{unit edges} and $M=\{e:x_e=\frac12\}$ for the \emph{half edges}. Rounding such points is one step in an algorithm for general fractional inputs \cite{HK}. The upper bound $x_e\le1$ matters. If edges may be doubled, the problem becomes the multigraph version, for which a factor $4/3$ on half-integral points goes back to Carr and Ravi \cite{CarrRavi}. Here a \emph{simple} subgraph is one that uses each edge of the input at most once.

\subsection{Results}

\begin{main}\label{thm:main}
Let $|V|\ge2$ and let $x\in\{0,\frac12,1\}^E$ satisfy $x(\delta(S))\ge2$ for all $\emptyset\neq S\subsetneq V$. There is a probability distribution on simple 2-edge-connected spanning subgraphs $H\supseteq U$ of the support of $x$ that omits every half edge with probability exactly $22/85$. In particular, for every $c\ge0$ some such $H$ has
\[
 c(H)\ \le\ c(U)+\tfrac{63}{85}\,c(M)\ \le\ \tfrac{126}{85}\,c^\top x .
\]
If $c$ is rational, a subgraph $H\supseteq U$ with this cost can be found in deterministic polynomial time.
\end{main}

The factor $126/85\approx1.48235$ is smaller than $3/2$ by $3/170$. The point need not be optimal or extreme. Unit edges are allowed, degrees are arbitrary and the number of half edges at a vertex may be odd. For this class de Azevedo proved $5/3$ in his 2024 thesis \cite[Theorem 20]{Azevedo}. Fu, Klein and Koh \cite[Theorem 1.1]{FKK} give $3/2$ whenever $x_e\le2/3$, by applying their result to $3x/2$. On half-integral inputs this restriction excludes unit edges. Their result also covers points with other denominators. For uniform link costs, even with arbitrary free edges, Alimi and M\"omke \cite[Theorem 1.3]{AM} obtain $4/3$ in deterministic polynomial time.

\paragraph{Bounded costs.}
When the most expensive link costs at most twice the cheapest, the guarantee for general points improves from $25/13\approx1.9231$ to $630/337\approx1.8694$. This application uses the December 2026 preprint of Hommelsheim and Kollenberg \cite{HK}. Write $\Mc$ for the cost ratio bound to distinguish it from the set $M$ of half edges.

\begin{corollary}\label{cor:hk}
Let $\Mc\ge1$ and let $G$ be a simple 2-edge-connected graph on at least three vertices with positive rational costs satisfying $\max_e c_e\le\Mc\min_e c_e$. Using \cite[Lemmas 4.2, 5.9 and 5.13]{HK}, one can find in deterministic polynomial time a 2-edge-connected spanning subgraph of cost at most
\[
 \left(2-\frac{44}{126\Mc+85}\right)\LP ,
\]
where $\LP$ is the optimum of \eqref{eq:lp}.
\end{corollary}

The earlier factor in \cite{HK} is $2-1/(5\Mc+3)$. At $\Mc=1$ our formula gives $378/211\approx1.7915$, where the stronger $4/3$ of Seb\H{o} and Vygen \cite{SeboVygen} already applies. The hypothesis of \cref{thm:main} matters here. An optimal solution of \eqref{eq:lp} need not be half-integral.

\paragraph{Uniform covers.}
For a 3-edge-connected cubic multigraph $G$ let $p^*(G)$ be the least $p$ such that some probability distribution on simple 2-edge-connected spanning subgraphs contains each edge with probability at most $p$.

\begin{main}\label{thm:cubic}
Every 3-edge-connected cubic multigraph $G$ satisfies
\[
  p^*(G)\ \le\ p_0:=\frac{117-3\sqrt{57}}{122}\approx0.773365 .
\]
Moreover, a random subgraph containing each edge with probability exactly $99/128=0.7734375$ can be sampled in expected polynomial time. At every essential 3-edge cut, $p^*(G)$ equals the larger value on the two capped sides, as in \eqref{eq:maxcut}.
\end{main}

Boyd and Legault \cite{BoydLegault} proved $p^*(G)\le4/5$ and Legault \cite{Legault} improved this to $7/9$. \Cref{thm:main} does not imply \cref{thm:cubic}. It keeps the unit edges with probability one, and the point $x\equiv\frac12$ on a cubic graph is infeasible. The Petersen graph shows that $p_0$ cannot be replaced by anything below $11/15$.

\paragraph{Composition.} The third result reaches $4/3$, the best possible factor for half-integral points (\cref{prop:prism}), on a class of points of unbounded size and nesting depth. A half-integral point with $x(\delta(v))=2$ at every vertex is called a \emph{half-integral subtour point}. Its unit edges form paths unless they form a Hamilton cycle. Contracting these paths gives a 4-regular multigraph $K$ whose cuts have at least four edges, and each contracted path remembers which two half edges were attached to each of its ends. We call this information a \emph{marking}. Splitting $K$ repeatedly along nontrivial 4-edge cuts yields its \emph{pieces}.

\begin{main}\label{thm:compose}
Let $x$ be a half-integral subtour point on a simple graph with at least three vertices, not integral. Suppose that $K$ can be split completely in such a way that every resulting piece is one of the following:
\begin{enumerate}[label=\textup{(\alph*)}]
\item a graph on at most $9$ vertices other than the doubled triangle,
\item a doubled triangle $K_3^{(2)}$,
\item a ring $C_m[\overline{K_2}]$ with $m\ge6$,
\item a simple bipartite graph with cyclic edge-connectivity at least $16$, that is, every cut with a cycle on each shore has at least $16$ edges.
\end{enumerate}
Then there is a probability distribution on simple 2-vertex-connected spanning subgraphs containing every unit edge with probability one and every half edge with probability exactly $\frac23$. In particular $c(H)\le c(U)+\frac23c(M)\le\frac43c^\top x$ for some $H$ in its support, for every $c\ge 0$.
\end{main}

The two-vertex piece and the doubled triangle have direct proofs. Class (a) rests on a finite computation, 57{,}640 exact laws covering all marked atoms on five to nine vertices. Classes (b) to (d) are proved by hand. The composition theorem behind \cref{thm:compose} (\cref{thm:glue}) reduces the $4/3$ bound for all half-integral subtour points, a consequence of a conjecture of de Azevedo (\cref{conj:T}), to a statement about single atoms. We also show that every half-integral point without unit edges has a simple 2-edge-connected rounding of cost at most $\frac43c^\top x$, at all degrees (\cref{thm:nounits}). For 4-regular supports this is due to Carr and Ravi.

\subsection{Relation to previous work}\label{sec:prior}

\begin{table}[t]
\centering\small
\caption{Factors relative to the cut relaxation and closely related bounds. ``Simple'' means that each edge is used at most once.}\label{tab:prior}
\begin{tabular}{@{}L{4.0cm}L{6.6cm}L{4.75cm}@{}}
\toprule
Source & Scope & Bound \\
\midrule
\Cref{thm:main} & All half-integral points, arbitrary $c\ge0$, exact omission rate $22/85$ & $126/85$, deterministic polynomial time for rational costs \\
\addlinespace[2.5pt]
\Cref{cor:hk} & General points under the hypotheses of \cite{HK} & $2-44/(126\Mc+85)$ \\
\addlinespace[2.5pt]
\Cref{thm:cubic} & 3-edge-connected cubic multigraphs & Cover at $p_0\approx0.773365$, sampler at $99/128$ \\
\addlinespace[2.5pt]
\Cref{thm:compose} & Composite half-integral subtour points & $4/3$, simple and 2-vertex-connected \\
\midrule
Carr, Ravi \cite{CarrRavi} and Boyd et al.\ \cite{BoydEtAl} & Half-integral points allowing copies, or 4-regular supports without units & $4/3$, simple in the 4-regular case without units \\
\addlinespace[2.5pt]
Boyd, Legault \cite{BoydLegault} & 3-edge-connected cubic graphs & Uniform cover at $4/5$, giving $8/5$ through \cref{cor:uniform} \\
\addlinespace[2.5pt]
Legault \cite{Legault} & 3-edge-connected cubic graphs & Uniform cover at $7/9$, giving $14/9$ through \cref{cor:uniform} \\
\addlinespace[2.5pt]
de Azevedo \cite{Azevedo} & All half-integral points & $5/3$, time $O(|V|^2)$ \\
\addlinespace[2.5pt]
Fu, Klein, Koh \cite{FKK} & All points with $x_e\le2/3$ & $3/2$, deterministic polynomial time \\
\addlinespace[2.5pt]
Hommelsheim, Kollenberg \cite{HK} & Simple graphs, $n\ge3$, positive rational costs of aspect ratio $\Mc$ & $2-1/(5\Mc+3)$ \\
\addlinespace[2.5pt]
Alimi, M\"omke \cite{AM} & All half-integral points, costs in $\{0,1\}$ & $4/3$, deterministic polynomial time \\
\addlinespace[2.5pt]
Alimi, Byrka, M\"omke \cite{ABM} & Weighted tree augmentation & Gap at most $1.85998001$ \\
\addlinespace[2.5pt]
Vogl \cite{Vogl} & Weighted 2-ECSS, all costs & $2-\varepsilon$ against a strengthened relaxation \\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:prior} separates the guarantees by input class and benchmark.

The reduction in \cref{sec:reduction} converts the cubic covers of Boyd and Legault and of Legault into factors $8/5$ and $14/9$ for all half-integral points. Thus $14/9$ is another benchmark for \cref{thm:main}, although Legault notes that his construction is not polynomial.

Weighted tree augmentation is the special case of 2-ECSS in which the edges of a spanning tree are free. Alimi, Byrka and M\"omke \cite{ABM} show that its cut relaxation has integrality gap below two. Vogl's theorem \cite{Vogl} covers all weighted instances of 2-ECSS but compares with a stronger relaxation than \eqref{eq:lp}. Half-integral points of the subtour polytope have been studied intensively for the travelling salesman problem, where the output must be a tour. The companion monograph \cite{KurzTSP} treats that question. Its results are neither used nor implied here. In particular, 2-edge-connected subgraphs carry no parity condition, and this is why several atoms that are difficult for tours are easy in \cref{sec:compose}.

\subsection{Overview and reading guide}

\paragraph{\Cref{thm:main}.} \Cref{sec:reduction} reduces a half-integral point to a cubic 3-edge-connected multigraph in which some edges are \emph{free} and every 3-edge cut contains a free edge. Such graphs split along 3-edge cuts into \emph{atoms}, and laws on the pieces can be spliced because the marginals determine what happens on three edges. In an atom we choose an edge to delete and suppress its ends. This operation can leave vertices without a free edge. We allow two such vertices per atom. With just one, we prove a stronger savings bound. With two, we compare two adjacent edges as possible centers of the deletion. A cut that blocks the second choice rules out every all-paid essential 3-edge cut after the first choice (\cref{lem:exclusion}). This lets us use the stronger bound on one smaller atom. The algorithm makes only one of the two recursive calls and reconciles the choices across a cut using at most four prices.

\paragraph{\Cref{thm:cubic}.} Here all edges must be treated alike. We refine Legault's two-edge deletion by a third deletion and control, through a charging scheme over the squares of the graph, how often a weighted inequality for a pair of deletions is reused.

\paragraph{\Cref{thm:compose}.} A 4-edge cut has a trace that the marginals do not determine. We impose a local condition at every vertex (\cref{def:balanced}) under which the possible trace laws form a triangle. A fixed marking at the contracted side forces the trace law onto one side of the triangle, and two convex sets that touch all three sides of a triangle must intersect. This makes the composition work at any depth.

\Cref{sec:evidence} collects the computational evidence and open problems. The proofs of \cref{thm:main,thm:cubic} are independent of all computations, and in \cref{thm:compose} only the atoms of orders five through nine use them.

\section{Reduction to covered cubic multigraphs}\label{sec:reduction}

\subsection{Conventions}

Graphs are finite, undirected and loopless, and may have parallel edges, which are distinct elements of the edge set. When a contraction creates loops we discard them. All remaining edges keep their identity through contractions, so an edge of a contracted graph is an edge of the original one. For a vertex set $S$ let $\delta(S)$ be the set of edges with exactly one end in $S$ and $\bd(S)=|\delta(S)|$. A \emph{shore} is a nonempty proper subset of the vertex set. For disjoint $S,T$ let $m(S,T)$ be the number of edges between them. We use the identities
\begin{equation}\label{eq:submod}
\begin{split}
 \bd(S)+\bd(T)&=\bd(S\cap T)+\bd(S\cup T)+2m(S\setminus T,\,T\setminus S)\\
 &=\bd(S\setminus T)+\bd(T\setminus S)+2m\bigl(S\cap T,\,V\setminus(S\cup T)\bigr).
\end{split}
\end{equation}

An edge set $H$ is a \emph{2-edge-connected spanning subgraph} of $G$ if every shore $S$ has $|\delta(S)\cap H|\ge2$. We abbreviate 2-edge-connected and 3-edge-connected by 2EC and 3EC. Cuts of $G/X$ are cuts of $G$. Hence a contraction of a 2EC or 3EC graph is again 2EC or 3EC, and if $H$ is a 2EC spanning subgraph of $G$, then its image is one of $G/X$, whether or not $H$ is connected inside $X$. A probability distribution on edge sets is called a \emph{law}. Adding edges preserves 2-edge-connectivity. Therefore, if a law omits an edge $e$ with probability larger than $q$, we may add $e$ on a suitable part of the event that it is omitted, so that the omission probability becomes exactly $q$ and nothing else changes. We call this \emph{padding}.

\begin{lemma}[Splicing]\label{lem:splice}
Let $X$ be a shore of $G$, let $H_1$ and $H_2$ be 2EC spanning subgraphs of $G/(V\setminus X)$ and $G/X$, and suppose that they use the same set $B\subseteq\delta(X)$ of cut edges. If $|B|\le3$, then $H_1\cup H_2$ is a 2EC spanning subgraph of $G$.
\end{lemma}
\begin{proof}
Delete the contracted vertex from $H_1$. Every component of what remains was joined to that vertex by at least two edges of $B$. Since $|B|\le3$ there is only one component, so $H_1$ is connected inside $X$. In the same way $H_2$ is connected inside $V\setminus X$. Let $S$ be a shore of $G$. If $S$ splits at most one of $X$ and $V\setminus X$, then $\delta(S)$ is a cut of $G/(V\setminus X)$ or of $G/X$ and contains two edges of $H_1$ or of $H_2$. If $S$ splits both, it separates an edge of $H_1$ inside $X$ and an edge of $H_2$ inside $V\setminus X$.
\end{proof}

A 4-edge trace can fail. If $H_1$ falls into two components after the contracted vertex is deleted, each with two cut edges, and $H_2$ does so with the same partition, then $H_1\cup H_2$ is disconnected.

\subsection{Cubic graphs and atoms}

In a cubic graph a 2EC spanning subgraph omits a matching, because every vertex keeps degree at least two. A 3-edge cut $\delta(X)$ is \emph{essential} if both shores have at least two vertices. By parity they then have at least three. Contracting either shore of an essential 3-edge cut of a cubic 3EC graph gives a smaller cubic 3EC graph. We call these two graphs the \emph{capped sides} and the contracted vertex the \emph{cap}. An \emph{atom} is a cubic 3EC multigraph without essential 3-edge cuts. Repeated splitting turns every cubic 3EC multigraph into atoms, its \emph{pieces}.

\begin{lemma}\label{lem:simple}
A cubic 3EC multigraph on more than two vertices is simple. An atom on at least six vertices has no triangle.
\end{lemma}
\begin{proof}
A pair of parallel edges with ends $u,v$ gives $\bd(\{u,v\})\le2$. A triangle gives a cut of size at most three with at least three vertices on the other side.
\end{proof}

Let $G$ be cubic and 3EC with a set $F$ of \emph{free} edges. The other edges are \emph{paid}. A vertex is \emph{covered} if it is incident with a free edge. A \emph{law of rate $q$} for $(G,F)$ is a law on 2EC spanning subgraphs of $G$ that contain $F$ and omit every paid edge with probability exactly $q$. If a graph is split at a 3-edge cut, free and paid edges keep their status.

\begin{lemma}\label{lem:splicelaw}
Let $\delta(X)$ be an essential 3-edge cut of $(G,F)$. If both capped sides have a law of rate $q$, then so does $(G,F)$.
\end{lemma}
\begin{proof}
At most one edge at the cap is omitted, in either law. So the set omitted on $\delta(X)$ is $\{e\}$ with probability $q$ for each paid edge $e\in\delta(X)$ and empty otherwise. The two sides have the same distribution of this trace. Draw the trace, then draw the two sides independently conditioned on it, and apply \cref{lem:splice}.
\end{proof}

\subsection{From half-integral points to cubic graphs}

\begin{lemma}[Two-edge cuts]\label{lem:twocut}
Let $x$ be a feasible half-integral point with support $G$, and let $\{u,v\}$ be a 2-edge cut of $G$. Then $u,v\in U$. No half edge becomes a loop in $G/u$, and $x$ restricted to $G/u$ is feasible. If $H'\supseteq U\cap E(G/u)$ is a 2EC spanning subgraph of $G/u$, then $H'\cup\{u,v\}$ is a 2EC spanning subgraph of $G$.
\end{lemma}
\begin{proof}
Since $x_u+x_v\ge2$, both are unit edges. An edge that becomes a loop is parallel to $u$ and crosses the same cut, so it is $v$. In particular, a paid loop cannot arise in this step. Feasibility is inherited because cuts of $G/u$ are cuts of $G$. Let $S$ be a shore of $G$. If $S$ does not separate the ends of $u$, then $\delta(S)$ is a cut of $G/u$. Otherwise it suffices to find a path in $H'\cup\{v\}$ joining the ends of $u$. If $v$ is parallel to $u$, take $v$. If not, $v$ lies on a cycle of $H'$ in $G/u$. In $G/u$ the two sides of the cut $\{u,v\}$ meet only in the edge $v$ and in the contracted vertex. So the cycle passes through the contracted vertex, entering from one side and leaving to the other (possibly along $v$ itself), and in $G$ it is a path joining the ends of $u$.
\end{proof}

\begin{lemma}[Expansion]\label{lem:expand}
Let $G$ be a 3EC multigraph and $w$ a vertex of degree $k\ge4$. One can replace $w$ by a cycle $C$ on $k$ new vertices, attaching one of the $k$ edges at $w$ to each vertex of $C$, so that the resulting graph is 3EC. Such an attachment is found in polynomial time.
\end{lemma}
\begin{proof}
Let $G_1,\dots,G_t$ be the components of $G-w$. Each sends at least three edges to $w$. Place the edges at $w$ around $C$ in the following cyclic order: one edge from each of $G_1,\dots,G_t$ in this order, then a second edge from each in the same order, then all remaining edges. If $t\ge2$ and $\mathcal I$ is a nonempty proper set of components, pick one component in $\mathcal I$ and one outside. Their first two edges alternate around $C$. Hence the edges of the components in $\mathcal I$ do not occupy an interval of $C$.

Consider a cut $\delta(S)$ of the new graph. If it does not split $C$, it is a cut of $G$. If it contains at least four edges of $C$, or two edges of $C$ and another edge, it has size at least three. Otherwise it consists of two edges of $C$. Then every component of $G-w$ lies on one side together with its attachments on $C$, and $S\cap C$ is a proper interval that is a union of attachment sets. This was excluded, and for $t=1$ it is impossible.
\end{proof}

\begin{proposition}[Reduction]\label{prop:reduction}
Let $x$ be a feasible half-integral point with half edges $M\ne\emptyset$. In polynomial time one can construct a cubic 3EC multigraph $\widehat G$ on at most $2|E|$ vertices with a free set $F$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the paid edges of $\widehat G$ are exactly the half edges of $x$,
\item every 3-edge cut of $\widehat G$ contains a free edge, and
\item for every $D\subseteq M$ such that $\widehat G-D$ is 2EC, the graph with edge set $(U\cup M)\setminus D$ is a 2EC spanning subgraph of the support of $x$.
\end{enumerate}
\end{proposition}
\begin{proof}
Start with the support of $x$. All its cuts have at least two edges, since $x_e\le1$. While there is a 2-edge cut $\{u,v\}$, contract $u$. By \cref{lem:twocut} no half edge is ever lost, so the process does not end in a single vertex and stops with a 3EC graph $G_1$ to which $x$ restricts as a feasible point. Then apply \cref{lem:expand} successively to all vertices of degree at least four. The result $\widehat G$ is cubic and 3EC. Declare the remaining unit edges and all edges of the inserted cycles free. This gives (i).

A 3-edge cut of $\widehat G$ that splits an inserted cycle contains one of its edges. Any other 3-edge cut is a cut of $G_1$. It contains a unit edge, because three half edges have total value only $\frac32$. This gives (ii). For (iii), contract the inserted cycles in $\widehat G-D$ and undo the contractions of unit edges by \cref{lem:twocut}. Each vertex of $\widehat G$ carries an edge end of the support, which bounds their number by $2|E|$.
\end{proof}

By (ii), every vertex of $\widehat G$ is covered. Cuts of a capped side are cuts of $\widehat G$, so the same holds for all pieces of $\widehat G$, including their caps.

\begin{corollary}[Uniform covers]\label{cor:uniform}
Suppose $p^*(G)\le p$ for all 3-edge-connected cubic multigraphs. Then for every half-integral point $x$ of \eqref{eq:lp} and every $c\ge0$ there is a simple 2EC spanning subgraph $H\supseteq U$ of cost at most $c(U)+p\,c(M)\le 2p\,c^\top x$.
\end{corollary}
\begin{proof}
A 2EC spanning subgraph of a cubic graph on $n$ vertices has at least $n$ of the $\frac{3n}2$ edges, so $p\ge\frac23$ and $c(U)+p\,c(M)\le2p\,c^\top x$. If $M=\emptyset$ take $H=U$. Otherwise take the law on $\widehat G$, add the free edges to every outcome, and apply \cref{prop:reduction}(iii).
\end{proof}

By \cref{lem:splicelaw}, applied with $F=\emptyset$, it is enough to know $p^*(G)\le p$ for atoms $G$. Thus the values $p=\frac45$ of Boyd and Legault and $p=\frac79$ of Legault, stated for simple graphs, give the factors $\frac85$ and $\frac{14}9$ for all half-integral points. The only atom that is not simple is the triple edge, where $p^*=\frac23$. \Cref{thm:main} improves on this by using property (ii), which a uniform cover ignores.

\section{Rounding below three-halves}\label{sec:rounding}

Give each paid edge $i$ a nonnegative price $w_i$, the saving from omitting it. Write $W=\sum_i w_i$. A \emph{deletion} is a set $D$ of paid edges with $G-D$ 2EC. A vertex incident with no free edge is a \emph{defect}. We use
\begin{equation}\label{eq:constants}
 q=\frac{22}{85},\qquad k=\frac1q-1=\frac{63}{22},\qquad
 \beta=k-3+\frac1k=\frac{295}{1386}.
\end{equation}

\begin{theorem}[Weighted atom bound]\label{thm:A}
A cubic atom with at most two defects has a deletion worth at least $q(W+B)$, where an empty maximum is zero and
\[
 B=\begin{cases}
 (k-2)\max_i w_i & \text{no defects, order at least six},\\
 \beta\max_i w_i & \text{no defects, order two or four},\\
 \beta\max_{i\ni x} w_i & \text{one defect }x,\\
 0 & \text{two defects}.
 \end{cases}
\]
\end{theorem}

\paragraph{From prices to probabilities.}
Call a paid edge $j$ eligible if there is no defect, or if the sole defect is an end of $j$. Since $k-2>\beta$, the theorem implies a law of rate $q$, with the option of raising the omission probability on one specified eligible edge to $q(1+\beta)$. Indeed, the convex hull of deletion indicators is closed under coordinatewise decreases within the nonnegative orthant, by padding. If the desired vector lay outside, a strictly separating price vector could be taken nonnegative. Replacing negative prices by zero leaves the maximum over deletions unchanged, since one may restore the corresponding edges, and cannot decrease the target value. This contradicts the theorem. Thus we may apply induction separately to smaller atoms and splice their laws by \cref{lem:splicelaw}, even with one bonus on an edge internal to its atom. Only cut-edge marginals must agree.

\subsection{Suppression and admissible directions}\label{sec:oneedge}

In a cubic atom $G$ of order at least six, delete a \emph{center} $e=xy$ and suppress its ends. If $a,b$ are the other neighbours of $x$ and $c',d'$ those of $y$, replace $axb,c'yd'$ by \emph{shortcuts} $s=ab,t=c'd'$. The edges of each path are its \emph{arms}. All four neighbours are distinct by \cref{lem:simple}. Write $H=G\circ e$ (\cref{fig:suppress}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.88,every node/.style={font=\small},v/.style={circle,fill=black,inner sep=1.4pt}]
\begin{scope}
\node[v,label=left:$a$] (a) at (-1.5,0.9){}; \node[v,label=left:$b$] (b) at (-1.5,-0.9){};
\node[v,label=below:$x$] (x) at (-0.6,0){}; \node[v,label=below:$y$] (y) at (0.6,0){};
\node[v,label=right:$c'$] (c) at (1.5,0.9){}; \node[v,label=right:$d'$] (d) at (1.5,-0.9){};
\draw (a)--(x)--(b) (c)--(y)--(d); \draw[thick,dashed] (x)--node[above]{$e$}(y);
\node at (0,-1.6){$G$};
\end{scope}
\draw[->] (2.4,0)--(3.2,0);
\begin{scope}[xshift=4.9cm]
\node[v,label=left:$a$] (a) at (-1.2,0.9){}; \node[v,label=left:$b$] (b) at (-1.2,-0.9){};
\node[v,label=right:$c'$] (c) at (1.2,0.9){}; \node[v,label=right:$d'$] (d) at (1.2,-0.9){};
\draw (a) to[bend left=25] node[left]{$s$} (b); \draw (c) to[bend right=25] node[right]{$t$} (d);
\draw[gray] (-0.25,1.2)--(-0.25,-1.2) (0.25,1.2)--(0.25,-1.2);
\node at (0,-1.6){$H=G\circ e$};
\end{scope}
\begin{scope}[xshift=10.3cm]
\draw (-1.9,-1.25) rectangle (0.2,1.25); \draw (-0.45,-1.25) rectangle (1.9,1.25);
\node at (-1.15,0.35){$A$}; \node at (1.15,0.35){$B$}; \node at (-0.12,0.35){$I$};
\node[v,label=below:$z$] at (-0.12,-0.15){}; \node[v,label=below:$y_1$] at (-1.15,-0.15){}; \node[v,label=below:$y_2$] at (1.15,-0.15){};
\node[v,label=right:$x$] at (-0.12,1.75){}; \node at (-1.2,1.75){$O$};
\node at (-1.5,-1.6){$T_1$}; \node at (1.5,-1.6){$T_2$};
\end{scope}
\end{tikzpicture}
\caption{Left and middle show deletion of $e$ and suppression of its ends. The essential 3-edge cuts of $H$ are nested between $s$ and $t$. The right panel shows the four corners in the proof of \cref{lem:directions}.}\label{fig:suppress}
\end{figure}

\begin{lemma}[Chain of cuts]\label{lem:chain}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H$ is cubic and 3EC.
\item Every essential 3-edge cut of $H$ separates the two shortcuts intact. For its shore $S$ containing $s$, $\delta_G(S\cup\{x\})=\delta_H(S)\cup\{e\}$.
\item These shores form a chain. Splitting at all of them gives either $H$ alone or two end atoms with one cap each and intermediate atoms with two caps each. Each original vertex meets at most two edges crossing any of these cuts in total, at most one in an end atom.
\end{enumerate}
\end{lemma}
\begin{proof}
Lift a shore by placing each suppressed vertex with its two neighbours if together and on either side otherwise. Its boundary grows by at most one, from restoring $e$. A cut of size at most two would lift to a cut of size at most three, hence with a singleton shore in $G$. This would already be a singleton in $H$, of degree three. For an essential cut of size three we cannot place $x,y$ together, since that would give an essential 3-edge cut in $G$. This proves (i) and (ii). Conversely, a 4-edge cut through $e$ keeping both pairs of arms intact gives an essential 3-edge cut in $H$, with at least two neighbours on each side.

Two incomparable shores containing $s$ have four nonempty corners, since both exclude $t$. By \eqref{eq:submod} the four boundaries sum to at most twelve. Each is at least three, so all equal three. The union of two adjacent corners would then have even boundary, a contradiction. Each further essential cut of a capped side lifts to an original essential cut, and nested cuts remain essential after capping since consecutive shores differ by a positive even number of vertices. Thus splitting in any order gives the stated pieces. All have order at least four by parity and are simple by \cref{lem:simple}. Each incident edge crossing one or more chain cuts goes to a cap in the vertex's own piece, at most one per cap.
\end{proof}

Call a cut \emph{paid} if all its edges are paid. With two defects $x,z$, exclude $xz$ from consideration. A direction $xy$ to a covered vertex is \emph{forbidden} if a paid 4-edge cut has a shore containing $y,z$ but excluding $x$ and both other neighbours of $x$. Otherwise it is \emph{admissible}. At a sole defect every direction is admissible.

\begin{lemma}\label{lem:directions}
At least two directions at each defect are admissible. For $y$ covered, $xy$ is forbidden precisely when an essential paid 3-edge cut of $G\circ xy$ puts $z$ on the side of the shortcut at $y$.
\end{lemma}
\begin{proof}
For the equivalence use \cref{lem:chain}(ii). A witnessing shore contains also a free neighbour of $y$, distinct from $z$. In an atom, if both shores of a 4-edge cut have size at least three, no vertex sends two or more edges across it. Removing such a vertex from its shore would give a nontrivial cut of size at most three. Thus only $xy$ leaves the witness at $y$, so suppression gives the required cut. Its edges are unchanged, regardless of shortcut prices.

If $xz$ exists, neither remaining direction can be forbidden, since its witness would have to include and exclude $z$. Otherwise suppose two witnesses $T_1,T_2$ exist for $xy_1,xy_2$. Write $A=T_1\setminus T_2$, $B=T_2\setminus T_1$, $I=T_1\cap T_2$, $O=V\setminus(T_1\cup T_2)$. They contain respectively $y_1,y_2,z,x$. No free edge joins distinct corners. Thus $|A|,|B|\ge2$ and $|O|\ge3$, since the third neighbour of $x$ and its free neighbour lie in $O$. By \eqref{eq:submod},
\[
 8=d(A)+d(B)+2m(I,O)=d(I)+d(O)+2m(A,B).
\]
Atomicity gives $d(A)=d(B)=4$ and $m(I,O)=0$. If $I=\{z\}$, two edges at $z$ go to one difference, say $A$, giving $d(A\cup\{z\})\le3$, impossible. Thus $d(I),d(O)\ge4$ and $d(O)=4$. Exactly two edges at $x$ leave $O$, again impossible.
\end{proof}

\subsection{The second center}

Let $e=xy$ be admissible at $x$. If $y$ has another paid edge $f=yv$, its third edge is free. With a second defect $z$, call $f$ \emph{blocked} if $v=z$ or an essential paid 3-edge cut of $G\circ f$ puts $z$ on the side of the shortcut at $v$. Test this with the original free edges, before fixing any new ones.

\begin{lemma}[Exclusion]\label{lem:exclusion}
If $f$ is blocked, $G\circ e$ has no essential paid 3-edge cut.
\end{lemma}
\begin{proof}
Suppose such a cut lifts to a paid 4-edge cut with shore $P$ containing $y,v$ and the free neighbour of $y$, and excluding $x$ and both other neighbours of $x$. Admissibility gives $z\notin P$, ruling out $v=z$. The blocking cut for $f$ therefore lifts to a paid 4-edge cut with shore $X$ containing $x,y$ and the free neighbour of $y$, excluding $v,z$. In particular $|X|\ge3$ and $|\overline X|\ge3$, since $v$ and both its neighbours other than $y$ lie outside $X$.

Set $A=X\setminus P$ and $B=P\setminus X$. Both are closed under free edges. The covered vertex $v$ and a free neighbour belong to $B$. At most one edge of $x$ leaves $X$ by the 4-edge cut observation above. Thus $A$ contains $x$ and another neighbour of $x$, which is covered since $z\notin X$. Its free neighbour also lies in $A$ and differs from $x$, so $|A|\ge3$. By atomicity and \eqref{eq:submod},
\[
 8=d(X)+d(P)\ge d(A)+d(B)\ge8.
\]
Hence $d(A)=4$, with $y$ and all of $B$ outside $A$. Since $xy$ leaves $A$, both other neighbours of $x$ lie inside. The complement of $A$ contains $y,z$ and witnesses that $xy$ was forbidden.
\end{proof}

\subsection{Prices and the three cases of the induction}

\paragraph{Charging a suppression.}
For a paid center of price $p$, designate at each end a most expensive paid arm of price $h$ if one exists. Give its shortcut price $h-p$ if positive, declaring it free otherwise. Two free arms always give a free shortcut. We may also force a shortcut free, or first fix a paid edge present, treating it as free at a separate cost $C$ equal to its price ($C=0$ otherwise).

Lift a child deletion by subdividing each present shortcut and omitting just the designated arm at each missing one. Omit the center exactly when both shortcuts survive. With one shortcut missing, the remaining arm and center add a path to the subdivided opposite shortcut. With both missing, the two remaining arms and center add a path with distinct ends. These operations preserve 2EC. If $j$ shortcuts are missing, the lift saves at least the child saving plus $p$, since $jp+p\ones[j=0]\ge p$.

Let $L_x,L_y$ be the sums of paid arm prices at the two ends after any fixing, less the corresponding shortcut prices (zero for free shortcuts). With ordinary pricing the loss is $\min(h,p)$ for one paid arm and $\min(h_1,h_2)+\min(\max(h_1,h_2),p)$ for two. Forcing costs the full arm sum. The child total is $W-p-C-L_x-L_y$. Hence a child bonus $B'$ gives the following gain above $qW$, measured in units of $q$,
\begin{equation}\label{eq:gain}
 \frac{w(D)-qW}{q}\ \ge\ kp-L_x-L_y-C+B'.
\end{equation}

\begin{proof}[Proof of \cref{thm:A}]
Induct on atom order. After a suppression we check that each piece has at most two defects. The induction hypothesis and the price-to-law argument then give a common rate on the pieces with any indicated internal bonus. Splice and take an outcome worth at least its expectation.

If $W=0$ take $D=\emptyset$. On a triple edge or $K_4$, partition the edges into three perfect matchings with 2EC complements. Omitting the paid part of the best matching saves at least $W/3$, sufficient since
\[
 \frac1{3q}-1=\frac{k-2}{3}=\frac{19}{66}>\beta .
\]

\emph{No defects.} Suppress a maximum-price paid edge of price $p$. Each end has at most one paid arm, so both shortcuts are free. Only caps can be defects, at most two per piece. The gain is at least $(k-2)p$.

\emph{One or two defects.} Choose a most expensive admissible direction $e=xy$ over all defects, with $x$ a defect. Put $a=w_e$. Another admissible edge at $x$ costs at most $a$, so the loss at $x$ is at most $2a$. Write $z$ for the other defect if present. Suppressing $e$ can create at most one new defect among surviving vertices, at the far end of the free arm at $y$. Without a split this leaves at most two. In a chain the $x$-end can have only $z$ and its cap. Any other piece containing $z$ has its cap facing $x$ covered by admissibility. Thus a middle piece has at most two defects, and so does the $y$-end, even with the new defect.

If $y$ has no other paid edge, the gain is at least $(k-2)a$. Otherwise put $f=yv$ and $\tau=w_f$. When $f$ is unblocked, we have two choices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppress $e$ normally, gaining at least $(k-2)a-\tau$.
\item Suppress $f$, forcing the shortcut at $y$ free. This costs $a$ and covers $x$. Since $v$ is covered, the loss there is at most $\tau$, giving gain at least $(k-1)\tau-a$. A new defect can occur only at the $v$-end. The same cap count applies since no essential paid cut puts $z$ on that side.
\end{enumerate}
The bounds meet at $\tau=(k-1)a/k$ with value $\beta a$. For a sole defect $a$ is its largest incident price, proving the required bonus.

\emph{Two defects, with $f$ blocked.} Let $b$ be the minimum price at $z$, excluding $f$ when $v=z$. Then $0\le b\le a$, as at least one of the two admissible directions at $z$ remains. Compare two modified operations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppress $f$ with the shortcut at $y$ forced free. If $v\ne z$, first fix a price-$b$ edge at $z$ present. This covers $z$ even if that edge is an arm at $v$, since then both arms there are free. The shortcut at $y$ covers $x$. Only the $v$-end can lose coverage, so each piece has at most two defects including caps. If $v=z$, suppression consumes $z$ and both its arms were paid, so no free incidence is lost there. Its loss is at most $\tau+b$. Either way the gain is at least $(k-1)\tau-a-b$.
\item Suppress $e$, forcing the shortcut at $y$ free at loss $\tau$. By \cref{lem:exclusion} every cap is covered. Only $z$ can be a defect. We can request a bonus on an unchanged internal paid edge at $z$ of price at least $b$. Indeed, if $z$ touches neither shortcut, at most two of its three edges meet caps. It cannot touch both shortcuts, since $x,y,z$ would form a triangle. If it touches one, it has two unchanged edges and at most one cap incidence in its end piece. When $v=z$ these two edges exclude $f$. The bonus applies even if $z$ is now covered. This gives gain at least $(k-2)a-\tau+\beta b$.
\end{enumerate}
The first bound suffices for $\tau\ge(a+b)/(k-1)$. Below that threshold the second suffices provided
\[
 (k-2)a+\beta b\ge\frac{a+b}{k-1}.
\]
Both sides are affine in $b$. At $b=0$ the difference is $(295/902)a$, and at $b=a$ it is
\[
 \left(k-2+\beta-\frac2{k-1}\right)a=\frac{94}{28413}a\ge0 .
\]
This includes $a=0$ and completes the induction.
\end{proof}

\begin{proof}[Distribution and cost in \cref{thm:main}]
If $M$ is empty take $U$. Otherwise every atom of \cref{prop:reduction} is covered. Splice its rate-$q$ laws and lift the deletion by part (iii) of the proposition. The expected cost is $c(U)+(63/85)c(M)\le(126/85)c^\top x$.
\end{proof}

\begin{remark}
For $q=1/4$ one can replace the bonus formula by $\beta=0$ and omit the second center entirely. Then $k=3$ and the ordinary gain $(k-2)a-\min(a,\tau)$ is nonnegative. This gives a shorter proof of about two and a half pages. Both the $126/85$ theorem and the earlier $3/2$ result have been verified in Lean v4.37.0 (\cref{sec:declarations}). For the two-center bounds, substituting $\beta=k-3+1/k$ into the endpoint equality at $b=a$ gives $2k^3-7k^2+4k-1=0$. Its root $k^*\approx2.86229$ in $(2,3)$ gives the limiting factor $2k^*/(1+k^*)\approx1.48217$, within $0.0002$ of $126/85$. This limits these inequalities alone.
\end{remark}

\subsection{A deterministic polynomial-time algorithm}\label{sec:algo}

For a given rational price vector we need only one deletion. At an atom the comparisons above choose a single recursive call. At a cut we price the possible traces so that the savings on the two sides add up, with a controlled error.

\paragraph{Oracle.}
For rational prices and tolerance $\varepsilon>0$ we seek
\begin{equation}\label{eq:oracle}
 w(D)\ge rW+J-\varepsilon .
\end{equation}
In ordinary calls $r=q$. Each piece has at most two defects and $J=0$ unless one eligible edge $j$ internal to a piece carries a request $J=q\beta w_j$. At the initial covered graph and its capped descendants every 3-edge cut meets $F$. There we take
\[
 r=q+\eta,\qquad \eta=\frac{1}{10\max(2,m)},\qquad J=0,
\]
where $m=|M|$ is fixed at the input. At a split keep the mode and pass any request to the unique side containing its internal edge. We use the chain decomposition of \cref{lem:chain} after each suppression.

Return $\emptyset$ if $rW+J\le\varepsilon$, calling such a query inactive. Use the best matching class in the two small bases, where $q(1+\beta)<1/3$ and $q+\eta\le21/68<1/3$. At a larger atom choose a sufficient gain as in the induction, recurse in ordinary mode with unchanged tolerance, then lift. Inequality \eqref{eq:gain} loses only the additive $\varepsilon$ in savings. The covered gain satisfies $q(k-2)\max_i w_i\ge\eta W$ in initial mode, since $q(k-2)=19/85$ and there are at most $m$ paid labels. A received request is discharged by the local bound. Only a two-defect atom creates a new request, and such an atom cannot have received one.

\paragraph{Trace table.}
Measure the graph by $N=|V|-2$. At an essential 3-edge cut let $a\le b$ be the measures of the capped sides, so $a+b=N$ and $a\ge2$. Give the sides tolerances $\varepsilon_s=\varepsilon a/N$ and $\varepsilon_\ell=\varepsilon b/N$. Trace $0$ omits no cut edge and trace $i$ omits the paid cut edge $i$. Put $p_i=r$ for $i\ne0$ and $p_0=1-\sum_{i\ne0}p_i$. Every probability is at least $1/5$, since $1-3q=19/85$ and initial mode has at most two paid cut edges.

Let $W_s$ be the internal price sum on the smaller side and $J_s$ its share of $J$. Store one deletion per trace with internal saving $v_i$, initially zero by deleting just the indicated edge or none in the 3EC capped side. Maintain $v_0\ge v_i$ by restoring the cut edge in a better witness. Set
\[
 \Delta=rW_s+J_s-\sum_i p_i v_i .
\]
While $\Delta>\varepsilon_s$, query that side at its internal prices with cut prices $b_i=v_0-v_i$, $b_0=0$, and tolerance $\Delta/2$. If the answer has trace $i$ and internal value $u$, then
\[
 u+b_i\ge rW_s+J_s+r\sum_{h\ne0}b_h-\Delta/2=v_0+\Delta/2 .
\]
Thus $u\ge v_i+\Delta/2$. Update the entry and, if necessary, trace $0$. The new deficit is at most $9\Delta/10$.

Finally query the larger side once with tolerance $\varepsilon_\ell$, original internal prices and cut prices $w_i+v_i-v_0$. Truncate negative prices to zero and restore those edges before reading the trace. This preserves feasibility and gives the signed lower bound, since truncation increases the total and restoration costs zero at the truncated prices. Splice the matching entry by \cref{lem:splice}. At trace $i$ the combined saving equals the larger side's signed saving plus $v_0$, counting cut edges once. Consequently it is at least
\[
 v_0+r\left(W-W_s+\sum_{i\ne0}(v_i-v_0)\right)+J-J_s-\varepsilon_\ell
 =r(W-W_s)+J-J_s+\sum_i p_i v_i-\varepsilon_\ell
 \ \ge\ rW+J-\varepsilon ,
\]
where the last inequality uses $\Delta\le\varepsilon_s$. This proves \eqref{eq:oracle} by induction on order.

\paragraph{Running time.}
Give an active call of measure $N\ge2$ potential $\Phi=N^{12}W/\varepsilon$. Activity implies $W/\varepsilon>1$. Suppression drops $N$ by two without increasing $W$ or changing $\varepsilon$. At a cut the queried deficits decrease geometrically, so $\sum_i1/\Delta_i\le10/\varepsilon_s$. Each small query has price sum at most $W_s+3v_0\le4W$, and the large one at most $W$ after truncation. Thus the sum of child potentials divided by $\Phi$ is at most
\[
 80(a/N)^{11}+(b/N)^{11}\le1-\tfrac9{10}a/N ,
\]
since $80/2^{10}<1/10$. Either step spends at least one unit of potential. All small queries are active, as their targets before error equal $v_0+\Delta$. Each active query therefore has at most one inactive child. The total call count is at most $2\Phi+1$ for an active root, and order two is handled directly.

\begin{proof}[Algorithmic conclusion of \cref{thm:main}]
Use \cref{prop:reduction} with $w_e=c_e$ on $M$. Keep everything if $W=0$. Otherwise take $\varepsilon=\eta W$ at the root. The saving is at least $(q+\eta)W-\varepsilon=qW$ and $W/\varepsilon=10\max(2,m)$. The graph has at most $2|E|$ vertices. Enumerating edge triples and testing connectivity suffices to find all relevant cuts. Each table iteration makes a call, so total work apart from arithmetic is polynomial.

Clear input denominators once. Prices and table entries are then integers, growing in total by at most a factor of four per recursion level at linear depth. A tolerance is inherited, multiplied by a ratio of sizes, or reset to half a deficit computed from integers and the fixed rates. All numbers have polynomial bit length.
\end{proof}

\begin{remark}\label{rem:meta}
For an explicit law, the metarounding method of Carr and Vempala \cite{CarrVempala} applies the ellipsoid method to the dual covering program with the weighted oracle as separator. It gives polynomially many deletions covering each paid edge with probability at least $q$. Padding one edge at a time gives equality and splits at most one outcome per edge.
\end{remark}

\subsection{Costs of bounded aspect ratio}\label{sec:hk}

\begin{proof}[Proof of \cref{cor:hk}]
Normalize the minimum cost to one and take an optimal basic solution of \eqref{eq:lp} of value $L$. Under the hypotheses of the corollary, Hommelsheim and Kollenberg's preprint \cite[Lemma 4.2]{HK} gives a subgraph costing at most $2L-g$, where $g\ge0$ is their gain for this solution. For the same $g$, their Lemmas 5.9 and 5.13 give, respectively, feasibility of a half-integral point and the cost bound $L+\Mc g$ for it. Both constructions are deterministic and polynomial. Apply \cref{thm:main} to the latter point and take the cheaper subgraph. For $\rho=126/85$ its cost is at most
\[
 \min\{2L-g,\rho(L+\Mc g)\}
 \le \left(2-\frac{2-\rho}{1+\rho\Mc}\right)L
 = \left(2-\frac{44}{126\Mc+85}\right)L .
\]
Indeed the decreasing and increasing bounds meet at $g=(2-\rho)L/(1+\rho\Mc)$. Rescaling preserves the ratio.
\end{proof}

\section{Uniform covers of cubic graphs}\label{sec:cubic}

Here every edge is paid. First let $G_1,G_2$ be the capped sides of any essential 3-edge cut in a cubic 3EC multigraph $G$. Then
\begin{equation}\label{eq:maxcut}
 p^*(G)=\max\{p^*(G_1),p^*(G_2)\}.
\end{equation}
Contracting either shore in a law on $G$ preserves all surviving marginals and 2EC, giving the lower bound. Conversely let $p$ be the right-hand side. On each side pad an optimal law to inclusion probability exactly $p$ on every edge. At the cap each specified edge is omitted alone with probability $1-p$, and all three survive with probability $3p-2$. The traces agree, so \cref{lem:splicelaw} gives the upper bound.

We may therefore prove \cref{thm:cubic} on atoms. In this section $q$ denotes the uniform omission rate for the cubic problem, independent of \eqref{eq:constants}. We write
\[
 r=\frac{1-q}{q},\qquad\text{so that}\quad p=1-q=\frac r{1+r}.
\]
The value $p_0$ corresponds to $r_0=\frac14(\sqrt{513}-9)=3.4123\ldots$, and $\frac{99}{128}$ to $r=\frac{99}{29}=3.4137\ldots$. Atoms on at most eight vertices have laws with $p\le\frac7{10}$ (\cref{app:small}), which we pad to the rate $q$. From now on $G$ is an atom on $n\ge10$ vertices unless stated otherwise, and we use induction on $n$.

\subsection{Legal deletions}

For a matching $D$ let $N(D)$ be the set of edges outside $D$ that share a vertex with an edge of $D$. Suppose that $G-D$ is connected and let $G\circ D$ be obtained by deleting $D$ and suppressing the ends of its edges. We call $D$ \emph{legal} if $1\le|D|\le3$ and $G\circ D$ is a 3EC cubic multigraph.

\begin{lemma}\label{lem:onestep}
Let $\pi$ be a probability distribution on legal deletions of $G$ such that
\begin{equation}\label{eq:move}
 \Pr[e\in N(D)]\ \le\ r\,\Pr[e\in D]\qquad\text{for every edge }e .
\end{equation}
If every 3EC cubic multigraph on fewer vertices has a law that omits each edge with probability $q=1/(1+r)$, then so does $G$.
\end{lemma}
\begin{proof}
Draw $D$ from $\pi$ and $H'$ from the law on $G\circ D$. Every edge of $G\circ D$ is an edge of $G-D-N(D)$ or represents a path consisting of edges of $N(D)$. Output all edges of the first kind that belong to $H'$, and all of $N(D)$. This arises from $H'$ by subdividing edges and adding paths between distinct vertices, so it is a 2EC spanning subgraph of $G$. An edge $e$ is omitted with probability
\[
 \Pr[e\in D]+q\bigl(1-\Pr[e\in D]-\Pr[e\in N(D)]\bigr)\ =\ q+(1-q)\Pr[e\in D]-q\Pr[e\in N(D)]\ \ge\ q .
\]
Padding gives equality.
\end{proof}

\subsection{Pairs of deletions}

Let $G$ be an atom on $n\ge8$ vertices. By \cref{lem:simple} it is simple and triangle-free. It contains no $K_{2,3}$ either, since its five vertices would span at least six edges and have boundary at most three, with at least three vertices on the other side. So \emph{two edges with a common vertex lie together in at most one square}, that is, in at most one 4-cycle.

Fix an edge $i=xa$, which we call a \emph{center}. The two other edges at $x$ and the two other edges at $a$ are its \emph{arms}. An arm $e$ at $x$ and an arm $f$ at $a$ are \emph{opposite}. The pair $\{e,f\}$ is \emph{good} if no 4-edge cut other than $\delta(\{x,a\})$ contains both. Otherwise it is \emph{bad}. A bad pair may still be legal, but we never use it.

\begin{lemma}\label{lem:pairs}
Let $G$ be an atom on $n\ge8$ vertices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A single edge is a legal deletion, and so is a good pair of opposite arms.
\item If $\{xy,az\}$ is a bad pair at the center $xa$, then the complementary pair, formed by the two other arms, is also bad.
\item At every center at least one of the two perfect pairings of opposite arms consists of two good pairs. If the center lies on a square, exactly one does.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Single edges are covered by \cref{lem:chain}(i). Let $D=\{xy,az\}$ be good. It is a matching, since $G$ has no triangle, and $G-D$ is connected. Suppose that $G\circ D$ has a cut of size at most two. Placing suppressed vertices along their paths, we get a shore $X$ of $G$ with $|\delta(X)\setminus D|\le2$ such that both $X$ and its complement contain an unsuppressed vertex. If $\bd(X)=3$, then one shore is a single vertex $v$, and $\delta(v)$ contains an edge of $D$. So $v$ was suppressed, a contradiction. If $\bd(X)=4$, then $D\subseteq\delta(X)$, and since $D$ is good, one shore is $\{x,a\}$. Both vertices were suppressed, a contradiction.

(ii) Let $b$ and $u$ be the third neighbours of $x$ and $a$. Let $X$ be a shore with $\bd(X)=4$ that contains $x$ but not $y$, such that $xy,az\in\delta(X)$ and $\{X,V\setminus X\}\ne\{\{x,a\},V\setminus\{x,a\}\}$. We claim that $a,b,u\in X$ and $y,z\notin X$.

If $a\notin X$, then $z\in X$, and $xa\in\delta(X)$. If $b\notin X$ as well, removing $x$ from $X$ gives a cut of size one. If $b\in X$, it gives a cut of size three. Its shore $X\setminus\{x\}$ misses $x,y,a$, so it is a single vertex and $b=z$. Then $x,a,b$ is a triangle. Hence $a\in X$ and $z\notin X$. If $b\notin X$, removing $x$ from $X$ again gives size three, so $X\setminus\{x\}$ is a single vertex and $X=\{x,a\}$, which was excluded. So $b\in X$, and by symmetry $u\in X$.

Now remove both $x$ and $a$ from $X$. The edges $xy$ and $az$ leave the cut and $xb$ and $au$ enter it. The new cut has size four, contains $xb$ and $au$, and is not $\delta(\{x,a\})$, because $y$ lies on the side of $x$ and $a$. So $\{xb,au\}$ is bad.

(iii) By (ii) it suffices to show that $\{xy,az\}$ and $\{xy,au\}$ are not both bad. Suppose they are. By the claim in (ii) there are shores $X\ni x,a,b,u$ and $Y\ni x,a,b,z$ with $y,z\notin X$ and $y,u\notin Y$ and $\bd(X)=\bd(Y)=4$. Let $Z=X\cap Y$. The edges $xy,az,au$ leave $Z$. Removing $x$ and $a$ from $Z$ removes these three from the cut and adds $xb$, so $\bd(Z)-2=\bd(Z\setminus\{x,a\})\ge3$. By \eqref{eq:submod}, $\bd(Z)+\bd(X\cup Y)\le8$. Hence $\bd(Z)=5$ and $\bd(X\cup Y)=3$. It follows that $Z\setminus\{x,a\}=\{b\}$ and $V\setminus(X\cup Y)=\{y\}$. Also $\bd(X\setminus Y)+\bd(Y\setminus X)\le8-2=6$, since $xy$ joins $Z$ to the complement of $X\cup Y$. So $X\setminus Y=\{u\}$ and $Y\setminus X=\{z\}$, and $n=6$, a contradiction.

If $xa$ lies on a square $x\,a\,z\,y$, then $\delta(\{y,z\})$ is a 4-edge cut that contains $xy$ and $az$. So $\{xy,az\}$ is bad.
\end{proof}

A center is \emph{flexible} if both pairings consist of good pairs. A flexible center lies on no square, and every other center has exactly one good pairing.

The next lemma locates bad partners by means of \cref{lem:chain}. For $e=xy$ let $H=G\circ e$ and let $s=ab$ be the shortcut at $x$ and $t=c'd'$ the one at $y$. If $H$ has essential 3-edge cuts, let $S$ be the smallest shore of such a cut containing $s$ and $T$ the smallest one containing $t$. By \cref{lem:chain}(iii) these shores are disjoint, and $S$ and $T$ with one cap each are atoms.

\begin{lemma}\label{lem:bad}
Let $e=xy$, let $xa$ be a center and $f=az$ an arm at $a$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H$ has an essential 3-edge cut, then $\{e,f\}$ is good if and only if $z\in S$.
\item If $H$ is an atom, then $\{e,f\}$ is good if and only if $z\notin\{c',d'\}$, that is, unless $e$ and $f$ are opposite edges of a square.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose $\{e,f\}$ is bad. By the claim in the proof of \cref{lem:pairs}(ii) there is a shore $X$ with $\bd(X)=4$ containing $x,a,b$ and not $y,z$. In $H$ consider $X\setminus\{x\}$. Not both of $c',d'$ lie in $X$, since otherwise $\bd_H(X\setminus\{x\})=1$. So $\bd_H(X\setminus\{x\})=3$. If this cut is essential, then $S\subseteq X\setminus\{x\}$ by \cref{lem:chain}(iii) and $z\notin S$. Otherwise its other shore is $\{z\}$. Then $V\setminus X=\{y,z\}$ has boundary four, so $y$ and $z$ are adjacent and $z\in\{c',d'\}$. If $H$ has an essential 3-edge cut, then $S$ does not contain $c'$ or $d'$, so $z\notin S$ again.

Conversely, if $z\in\{c',d'\}$, then $\delta(\{y,z\})$ shows that $\{e,f\}$ is bad. If $S$ exists and $z\notin S$, then $\delta(S\cup\{x\})$ is a 4-edge cut by \cref{lem:chain}(ii). It contains $e$ and $f$ and differs from $\delta(\{x,a\})$ since $b\in S$. So $\{e,f\}$ is bad.
\end{proof}

\subsection{Three deletions}

We call an edge \emph{exceptional} if it lies on at least two squares. Let $B$ be the set of exceptional edges, and let $d_e$ be the number of exceptional edges adjacent to $e$. Edges outside $B$ are \emph{ordinary}.

\begin{lemma}\label{lem:exceptional}
Let $n\ge10$. Then $B$ is a matching. If $e\in B$ and $f$ is adjacent to $e$, then $e$ and $f$ lie on a common square. In particular, no center adjacent to an exceptional edge is flexible.
\end{lemma}
\begin{proof}
Let $e=va\in B$ and let $b,c$ be the other neighbours of $v$. A square through $va$ contains $vb$ or $vc$. Since each of the pairs $\{va,vb\}$, $\{va,vc\}$ lies on at most one square, each lies on exactly one. The same holds at $a$. This proves the second statement, and the third follows because a flexible center lies on no square. Suppose $va$ and $vb$ are both exceptional. Then all three pairs of edges at $v$ lie on squares. The corners of these squares opposite to $v$ are distinct, since otherwise two vertices would have the common neighbours $a,b,c$. They differ from $a,b,c$, since $G$ has no triangle. So $v$, its neighbours and the three corners are seven vertices spanning at least nine edges, and their boundary is at most $21-18=3$. The other shore has at least three vertices, a contradiction.
\end{proof}

By \cref{lem:exceptional}, $d_e\le2$ for every edge $e$, and $d_e=0$ for $e\in B$.

\begin{lemma}\label{lem:triples}
Let $n\ge10$ and let $e=xy$ be ordinary. Let $a,b$ be the other neighbours of $x$ and $c',d'$ those of $y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H=G\circ e$ is an atom, there are good partners $f$ of $e$ at the center $xa$ and $g$ of $e$ at the center $xb$ such that $\{e,f,g\}$ is legal. The same holds at $y$.
\item If $H$ has an essential 3-edge cut, then for each center $i\in\{xa,xb\}$, each center $j\in\{yc',yd'\}$, and all good partners $f$ of $e$ at $i$ and $g$ of $e$ at $j$, the set $\{e,f,g\}$ is legal.
\item If $d_e>0$, then $H$ has an essential 3-edge cut.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The graph $H$ is an atom on at least eight vertices. By \cref{lem:pairs}(iii), applied in $H$ to the center $s=ab$, the four arms of $s$ split into two disjoint good pairs. Each pair has one arm at $a$ and one at $b$. An edge between $\{a,b\}$ and $\{c',d'\}$ produces a square through $e$, and different edges produce different squares. Since $e$ is ordinary, there is at most one such edge, and one of the two pairs $\{f,g\}$ avoids it. By \cref{lem:bad}(ii), $f$ and $g$ are good partners of $e$. They are disjoint from $e$ and from each other, and they are edges of $H$ other than $s$ and $t$. So $G\circ\{e,f,g\}=H\circ\{f,g\}$, which is 3EC by \cref{lem:pairs}(i).

(ii) Say $i=xa$ and $f=az$. By \cref{lem:bad}(i), $z\in S$, so $f$ is an edge inside $S$. In the same way $g$ is an edge inside $T$, and $S\cap T=\emptyset$. The atom formed by $S$ and a cap has at least four vertices. Deleting $f$ in it and suppressing the ends gives a 3EC cubic multigraph, by \cref{lem:chain}(i) or, for $K_4$, because the result is the triple edge. The cap is not suppressed. The same is true for $T$ and $g$. We now use the following fact. \emph{If $\bd(X)=3$ in a cubic multigraph $Q$, and $Q/X$ and $Q/(V\setminus X)$ are 3EC, then $Q$ is 3EC.} Indeed, a cut that splits only one of the two shores is a cut of $Q/X$ or $Q/(V\setminus X)$. If a cut splits $X$ into $X_1$ and $X_2$, then $6\le\bd(X_1)+\bd(X_2)=3+2m(X_1,X_2)$, so it has two edges inside $X$. If it splits both shores, it has at least four edges. Applying this fact to $H\circ f$ with the cut around $S$, and then to $H\circ\{f,g\}$ with the cut around $T$, we see that $G\circ\{e,f,g\}=H\circ\{f,g\}$ is 3EC.

(iii) By symmetry let $xa$ be exceptional. By \cref{lem:exceptional} there is a square $\{x,a,w,b\}$ through $xa$ and $xb$. Since $G$ has no triangle, $y$ is adjacent to neither $a$ nor $b$, so $w\ne y$. The boundary of the square has four edges, one of which is $e$. At most one of $c',d'$ belongs to $\{a,w,b\}$, so this set has boundary three in $H$. The other shore has $n-5\ge5$ vertices.
\end{proof}

\subsection{A weighted inequality}

Let $r_0\le r<\frac72$. We show that for every weight vector $w\ge0$ some legal deletion satisfies
\begin{equation}\label{eq:weights}
   w(N(D))\ \le\ r\,w(D).
\end{equation}
Let $W=\sum_ew_e$. If $W=0$ there is nothing to prove. Let $W>0$ and suppose that \eqref{eq:weights} fails for all legal deletions. Let $A$ be the adjacency matrix of the line graph of $G$, a simple 4-regular graph, and define
\[
 b_e=(Aw)_e-r\,w_e,\qquad t_i=(Ab)_i-2w_i,\qquad L=\sum_eb_e=(4-r)W,\qquad \Sigma=\sum_it_i=(14-4r)W .
\]
Since a single edge is legal, $b_e>0$ for all $e$. For a good pair $\{e,f\}$ at the center $i$, the edge $i$ is counted twice in $(Aw)_e+(Aw)_f$, so
\begin{equation}\label{eq:slack}
 \sigma_i(e,f):=b_e+b_f-w_i>0 .
\end{equation}
The two numbers $\sigma_i$ of a good pairing at $i$ add up to $t_i$. In particular $t_i>0$. Finally, let $\{e,f,g\}$ be a triple from \cref{lem:triples}, with centers $i$ and $j$. Both centers are counted twice, so $b_e+b_f+b_g-w_i-w_j>0$, that is,
\begin{equation}\label{eq:triple}
   b_e\ <\ \sigma_i(e,f)+\sigma_j(e,g) .
\end{equation}

We bound $L$ from above by a multiple of $\Sigma$. This uses \eqref{eq:triple} for ordinary edges and the following estimate for exceptional ones.

\begin{lemma}\label{lem:exc}
For $e\in B$ and a center $i$ adjacent to $e$, let $\sigma_{ie}$ be the number $\sigma_i$ of the good pair at $i$ that contains $e$. Then
\begin{equation}\label{eq:L}
 L\ \le\ \sum_{e\notin B}\Bigl(1+\frac{r\,d_e}6\Bigr)b_e\ +\ \frac13\sum_{e\in B}\ \sum_{i\text{ adjacent to }e}\sigma_{ie}\ -\ \frac r6\sum_{i\in B}t_i .
\end{equation}
\end{lemma}
\begin{proof}
By \cref{lem:exceptional} the center $i$ has a unique good pairing, so $\sigma_{ie}$ is well defined. By \eqref{eq:slack} and $b_f>0$ we have $b_e\le w_i+\sigma_{ie}$. Summing over the four centers adjacent to $e$ and using $(Aw)_e=b_e+rw_e$ gives $3b_e\le rw_e+\sum_i\sigma_{ie}$. Substitute $2w_e=(Ab)_e-t_e$ and sum over $e\in B$. Since $B$ is a matching, $\sum_{e\in B}(Ab)_e=\sum_{e\notin B}d_eb_e$.
\end{proof}

\paragraph{Averaging.} For each ordinary edge $e$ we average \eqref{eq:triple} over several triples. If $H=G\circ e$ is an atom, take one triple at $x$ and one triple at $y$ from \cref{lem:triples}(i), each with probability $\frac12$. If $H$ has an essential 3-edge cut, choose a center $i$ at $x$ and a center $j$ at $y$ independently from any two distributions, and use \cref{lem:triples}(ii). In both cases let $\pi_e(i)$ be the probability that the center $i$ takes part. At each end of $e$ the two values add up to one, and
\begin{equation}\label{eq:avg}
  b_e\ <\ \sum_{i\text{ adjacent to }e}\pi_e(i)\cdot\bigl(\text{an average of the numbers }\sigma_i(e,\cdot)\text{ over good partners of }e\bigr).
\end{equation}
Thus $\pi_e\equiv\frac12$ is always possible. Fix a number $\zeta$ and put $c=1+\frac r6$, where
\begin{equation}\label{eq:zrange}
 0<\zeta\le\tfrac12\le c\zeta\le1 .
\end{equation}
We use $\pi_e(i)=\frac12$ with one exception. If $d_e>0$ and at some end of $e$ exactly one of the two centers is flexible, then this flexible center gets the value $\zeta$ and the other one $1-\zeta$. By \cref{lem:triples}(iii) this is allowed. If $d_e>0$, we also choose uniformly among the good partners of $e$ at the selected center. If $d_e=0$, the partner is whichever one \cref{lem:triples} supplies.

Inserting \eqref{eq:avg} into \eqref{eq:L} bounds $L$ by a sum over centers. The \emph{charge} at a center $i$ is the sum of all terms that contain some $\sigma_i(\cdot,\cdot)$, minus $\frac r6t_i$ if $i\in B$. An ordinary arm $e$ of $i$ contributes $(1+\frac{rd_e}6)\pi_e(i)$ times an average of its numbers $\sigma_i(e,\cdot)$. An exceptional arm $e$ contributes $\frac13\sigma_{ie}$.

\begin{lemma}\label{lem:charge}
The charge at $i$ is at most $\bigl(\frac32-\zeta\bigr)c\,t_i$ if $i$ is not flexible, and at most $(1+c\zeta)\,t_i$ if $i$ is flexible.
\end{lemma}

The proof is a short case analysis, given in \cref{app:charge}.

\begin{proof}[Proof of the bound $p_0$ in \cref{thm:cubic}]
Choose
\[
 \zeta=\frac34-\frac1{2c},\qquad\text{so that}\qquad \Bigl(\frac32-\zeta\Bigr)c=1+c\zeta=\frac12+\frac{3c}4=\frac54+\frac r8=:K .
\]
The conditions \eqref{eq:zrange} are equivalent to $\frac43\le c\le2$, that is, $2\le r\le6$, so they hold. Every vertex is incident with an ordinary edge, so the strict inequality \eqref{eq:triple} is used at least once, with a positive coefficient. By \cref{lem:charge}, $L<K\Sigma$. On the other hand,
\[
 \frac{L-K\Sigma}W=(4-r)-\Bigl(\frac54+\frac r8\Bigr)(14-4r)=\frac{4r^2+18r-108}8 ,
\]
which is zero at $r=r_0=\frac14(\sqrt{513}-9)$ and positive for $r>r_0$. This is a contradiction, so \eqref{eq:weights} holds for some legal deletion. Now let $r=r_0$. By linear programming duality there is a distribution on legal deletions satisfying \eqref{eq:move}. Then \cref{lem:onestep} and induction give omission probability $1/(1+r_0)$ for every edge, starting from the atoms on at most eight vertices. Since $\sqrt{513}=3\sqrt{57}$,
\[
 p^*(G)\ \le\ \frac{r_0}{1+r_0}=\frac{\sqrt{513}-9}{\sqrt{513}-5}=\frac{117-3\sqrt{57}}{122}=p_0 .\qedhere
\]
\end{proof}

\subsection{Sampling}\label{sec:sampling}

\begin{proof}[Proof of the sampling statement in \cref{thm:cubic}]
Take $r=\frac{99}{29}>r_0$ and $q=\frac{29}{128}$. By the preceding proof a distribution satisfying \eqref{eq:move} exists. At an atom on at least ten vertices, enumerate the $O(n^3)$ matchings with one, two or three edges, test legality, and solve the linear program \eqref{eq:move} exactly. A basic solution has polynomial encoding length. Sample $D$, recurse on $G\circ D$, and lift. The omission probability of each edge before padding is known from $\Pr[e\in D]$ and $\Pr[e\in N(D)]$, so padding is explicit. Atoms on at most eight vertices have fixed laws, padded to the rate $q$. The coefficients of the linear programs do not depend on the depth of the recursion.

At an essential 3-edge cut, sample the larger side once. Then sample the smaller side repeatedly until the two traces agree. All four traces have positive probability. If trace $\tau$ has probability $P(\tau)$, the expected number of repetitions is $\sum_\tau P(\tau)/P(\tau)=4$. Let $\Theta(N)$ be the largest expected time over all graphs with $|V|-2\le N$. A deletion of one to three edges lowers $N$ by two, four or six. A cut splits $N=\alpha+\beta$ with $2\le\alpha\le\beta$. By Wald's identity, $\Theta(N)$ is at most
\[
 N^{O(1)}+\Theta(N-2)\qquad\text{or}\qquad N^{O(1)}+\Theta(\beta)+4\Theta(\alpha),
\]
respectively. For $k\ge4$ we have $N^k-(N-2)^k\ge N^{k-1}$ and
\[
 (\alpha+\beta)^k-\beta^k-4\alpha^k\ \ge\ (k-3)\,\alpha\beta^{k-1}\ \ge\ 2(k-3)(N/2)^{k-1}.
\]
So a constant multiple of a sufficiently large power of $N$ bounds $\Theta(N)$.
\end{proof}

\begin{remark}
The Petersen graph shows $p^*\ge\frac{11}{15}$ in general. It has no Hamilton cycle, so every 2EC spanning subgraph has at least $11$ of its $15$ edges. Equality holds for this graph. After deletion of a vertex $v$ it has a Hamilton cycle with nine edges, and adding two of the three edges at $v$ gives a 2EC spanning subgraph with 11 edges. Averaging over the edge-transitive automorphism group yields $\frac{11}{15}$. Deletions of at most three edges cannot by themselves prove a bound below $\frac{10}{13}$. On an atom of girth at least seven, a matching of size $l\le3$ has $|N(D)|=3l+k$, where $k\ge1$ is the number of components of the forest induced by its ends. This is at least $4$, $7$ and $10$ for $l=1,2,3$. Uniform weights therefore force $r\ge\frac{10}3$ in \eqref{eq:weights}.
\end{remark}

\section{The factor 4/3 by composition}\label{sec:compose}

\subsection{The lower bound}

\begin{proposition}\label{prop:prism}
There is a half-integral subtour point $x$ and a cost vector $c\ge0$ for which every simple 2-edge-connected spanning subgraph of the support costs at least $\frac43c^\top x$. Moreover $x$ is an optimal solution of \eqref{eq:lp} for $c$.
\end{proposition}
\begin{proof}
Take two disjoint triangles joined by a perfect matching of three unit edges of cost zero, and let the six triangle edges be half edges of cost one. A cut that separates the ends of two unit edges has value at least two. A cut that separates the ends of exactly one unit edge splits a triangle, and a cut that separates none crosses both triangles. So $x$ is feasible, and $c^\top x=3$. Conversely, for every feasible point the degree constraints of the six vertices add up to a total value of at least six on all edges, and the three matching edges contribute at most three. So $3$ is the optimum. A 2-edge-connected spanning subgraph contains at least two edges of each triangle, since otherwise some vertex has degree at most one. So it costs at least four.
\end{proof}

This example is well known, see \cite{AM}. By \cref{thm:main,prop:prism}, the best factor for half-integral points lies between $\frac43$ and $\frac{126}{85}$.

\subsection{Points without unit edges}

\begin{theorem}\label{thm:nounits}
Let $G$ be a 4-edge-connected multigraph and $e$ an edge of $G$. There is a law on 2EC spanning subgraphs of $G-e$ that contains every edge other than $e$ with probability exactly $\frac23$. Consequently every feasible half-integral point $x$ without unit edges satisfies $c(H)\le\frac23c(M)=\frac43c^\top x$ for some simple 2-edge-connected spanning subgraph $H$, for every $c\ge0$.
\end{theorem}

For 4-regular graphs this is the theorem of Carr and Ravi \cite{CarrRavi} in the form given by Boyd et al.\ \cite{BoydEtAl}. The proof for general degrees is a small variation.

\begin{proof}
The second statement follows from the first. The support of $x$ is 4-edge-connected, and we may pad the edge $e$. We prove the first statement by induction on $|V|+|E|$. By padding, load at most $\frac23$ suffices. Loops may arise below. We apply induction to the graph without them and then add each loop independently with probability $\frac23$. If the edge in the role of $e$ is itself a loop, we use any other edge in its place and pad.

If $|V|=2$, choose a uniform pair from three edges other than $e$, then pad the remaining edges other than $e$.

Suppose $e$ lies in a 4-edge cut $\delta(X)$ and both shores have at least two vertices. By induction both contractions have such laws. In each outcome at least two of the three cut edges other than $e$ are present, while the expected number is two. So always exactly two are present, and each pair has probability $\frac13$ on both sides. Couple the two laws along this trace and apply \cref{lem:splice}.

Suppose now that $e$ lies in no 4-edge cut with at least two vertices on both shores. If no end of $e$ has degree four, then $G-e$ is 4-edge-connected, and we apply induction to $G-e$ and pad. Otherwise let $e=va$ with $\deg v=4$, and let $f=vb$, $g=vc'$, $h=vd'$ be the other edges at $v$. For each of the three pairings of $e,f,g,h$ consider the graph obtained by deleting $v$ and joining the ends of each pair by a new edge. Call the pairing \emph{admissible} if this graph is 4-edge-connected.

\emph{At least two pairings are admissible.} Let $X$ be a shore of $G-v$. If $X$ contains zero, one, three or four of the ends $a,b,c',d'$, counted with the edges $e,f,g,h$, or two ends belonging to different pairs, then the new cut around $X$ is at least as large as a cut of $G$. So the pairing $\{ef,gh\}$ can fail only if, after complementing in $V\setminus\{v\}$, there is a set $X$ with $a,b\in X$ and $c',d'\notin X$ and $\bd(X)\le5$. Suppose that $\{eg,fh\}$ also fails, with a set $Y$ such that $a,c'\in Y$, $b,d'\notin Y$ and $\bd(Y)\le5$. Three of the four edges at $v$ lead to $X\cup Y$, so $\bd(X\cup Y)=\bd(X\cup Y\cup\{v\})+2\ge6$. With $\bd(X\cap Y)\ge4$, \eqref{eq:submod} gives $\bd(X)=\bd(Y)=5$ and $\bd(X\cap Y)=4$. The edge $e$ joins $X\cap Y$ to the complement of $X\cup Y$, so $\bd(X\setminus Y)+\bd(Y\setminus X)\le8$, and both terms equal four. But then $\bd(X)=\bd(X\setminus Y)+\bd(X\cap Y)-2m(X\setminus Y,X\cap Y)$ is even, a contradiction.

Name the edges so that $\{ef,gh\}$ and $\{eg,fh\}$ are admissible, and choose one of these two pairings with probability $\frac12$. Apply induction to the smaller graph with the new edge at $a$ in the role of $e$. In the first case the other new edge $k$ replaces the path of $g$ and $h$. If the outcome contains $k$, replace $k$ by $g$ and $h$. Otherwise add $f$ and $g$. Both operations give a 2EC spanning subgraph of $G-e$. In this case $g$ has load one, $h$ has load $\frac23$ and $f$ has load $\frac13$. In the second case the roles of $f$ and $g$ are exchanged. On average $f$, $g$ and $h$ have load $\frac23$, and so does every other edge.
\end{proof}

We now allow unit edges and require them to survive each splice.

\paragraph{Scope of vertex connectivity.}
The stronger conclusion of \cref{thm:compose} uses the degree equations, nested 4-edge cuts and the two-sided attachments of unit paths. Arbitrary half-integral cut points, even integral ones, can have a cut vertex. Two unit triangles sharing exactly one vertex satisfy \eqref{eq:lp}, yet every connected spanning subgraph has that cut vertex. Reversing the two-edge cut contractions of \cref{sec:reduction} guarantees only edge connectivity. The arbitrary-degree result in \cref{thm:nounits} likewise asserts only 2EC.

\subsection{Marked graphs and balanced laws}

Let $K$ be a loopless 4-regular multigraph on at least two vertices in which every cut has at least four edges. All cuts of $K$ are even. A \emph{marking} $\mu$ of $K$ assigns to every vertex $v$ a partition $\mu_v$ of the four edges in $\delta(v)$ into two \emph{blocks} of two edges. A pair of edges at $v$ is \emph{crossing} if the two edges belong to different blocks.

\begin{definition}\label{def:balanced}
A \emph{balanced law} for $(K,\mu)$ is a probability distribution on sets $D\subseteq E(K)$ such that
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item $K-D$ is 2EC,
\item for every vertex $v$, the set $D_v=D\cap\delta(v)$ is a single edge or a crossing pair,
\item $\Pr[D_v=\{e\}]=\frac16$ for every $v$ and every $e\in\delta(v)$,
\item $\Pr[e\in D]=\frac13$ for every $e\in E(K)$.
\end{enumerate}
The graph $K$ is \emph{balanced} if $(K,\mu)$ has a balanced law for every marking $\mu$.
\end{definition}

\begin{lemma}\label{lem:lift}
Let $x$ be a half-integral subtour point on a simple graph with at least three vertices, and suppose $x$ is not integral. Contract every path formed by unit edges to a vertex. The half edges form a graph $K$ as above. Mark a vertex that arises from a path with ends $u\ne u'$ by the two half edges at $u$ and the two half edges at $u'$, and mark the other vertices arbitrarily. If $(K,\mu)$ has a balanced law, then the graphs $(U\cup M)\setminus D$ are simple 2-vertex-connected spanning subgraphs of the support of $x$ that contain every half edge with probability exactly $\frac23$.
\end{lemma}
\begin{proof}
At every vertex there are two unit edges, or one unit edge and two half edges, or four half edges. A cycle of unit edges has empty boundary, so it would be all of the graph and $x$ would be integral. Hence the unit edges form disjoint paths, and each end of a path is incident with exactly two half edges. If a half edge joined the two ends of a path $P$, then $x(\delta(P))\le1$, so $P$ would contain all vertices. Its ends would be joined by two parallel half edges, but the graph is simple. So $K$ is loopless and 4-regular, and since cuts of $K$ consist of half edges, they have at least four edges. There are at least two vertices in $K$.

Let $H=(U\cup M)\setminus D$. By (B2), at most one half edge is missing at each end of a path, and one or two are missing at a vertex with four half edges. So all degrees in $H$ are two or three. We show that $H$ is 2EC. Let $S$ be a shore. If $S$ splits no path, then $\delta(S)$ is a cut of $K$ and contains two edges of $K-D$. If $\delta(S)$ contains at least two unit edges, there is nothing to show. Otherwise $S$ splits exactly one path $P$, in one edge, with $u\in S$ and $u'\notin S$. Suppose that this is the only edge of $H$ in $\delta(S)$. Let $v$ be the vertex of $K$ arising from $P$. The surviving half edges at $u$ lead to $S\setminus P$ and those at $u'$ lead to the complement of $S\cup P$. Both sets are nonempty, and in $K-D$ there is no edge between them. At most three edges of $K-D$ are incident with $v$, so one of the two sets has boundary at most one in $K-D$. This contradicts (B1).

A 2EC graph on at least three vertices with maximum degree three is 2-vertex-connected. If $v$ were a cut vertex, each component of $H-v$ would be joined to $v$ by at least two edges, and $v$ would have degree at least four. In particular, deletion of any vertex of a unit path, including an endpoint, leaves each nonempty remnant attached through a surviving half edge at its outer end. The loads follow from (B4).
\end{proof}

\subsection{Composition}

A cut $\delta(X)$ of $K$ is \emph{nontrivial} if $|X|,|V(K)\setminus X|\ge2$. Let $\delta(X)$ be a nontrivial 4-edge cut. The two graphs $K/X$ and $K/(V(K)\setminus X)$ are again of the type considered and have fewer vertices. Repeated splitting ends with graphs that have no nontrivial 4-edge cut, the \emph{pieces} of $K$. They may depend on the choice of the cuts. All statements below hold for every choice.

\begin{lemma}\label{lem:atoms4}
A piece has two vertices joined by four parallel edges, or three vertices and is a doubled triangle, or it is a simple 4-regular graph on at least five vertices all of whose nontrivial cuts have at least six edges.
\end{lemma}
\begin{proof}
On three vertices the degree equations force every multiplicity to be two. Let there be at least four vertices. If two of them are joined by $k$ parallel edges, their union has boundary $8-2k$. This is not four, and at least four, so $k\le1$. A simple 4-regular graph has at least five vertices. Cuts are even.
\end{proof}

A simple 4-regular graph as in \cref{lem:atoms4} is called an \emph{atom} in this section.

\begin{lemma}\label{lem:triangle}
Two compact convex subsets of a triangle that both meet all three sides intersect.
\end{lemma}
\begin{proof}
If they are disjoint, there are an affine function $\ell$ and a number $\theta$ with $\ell<\theta$ on the first set and $\ell>\theta$ on the second. Two of the three corners satisfy $\ell\ge\theta$, or two satisfy $\ell\le\theta$. The side joining them then misses the first or the second set.
\end{proof}

\begin{theorem}[Composition]\label{thm:glue}
Let $\delta(X)$ be a nontrivial 4-edge cut of $K$. If $K/X$ and $K/(V(K)\setminus X)$ are balanced, then $K$ is balanced. Hence $K$ is balanced if all its pieces are.
\end{theorem}
\begin{proof}
Fix a marking $\mu$ of $K$. Let $K_1=K/(V(K)\setminus X)$ with contracted vertex $\kappa$. Its other vertices inherit their marks. Consider all laws on $K_1$ that satisfy (B1) to (B4), except that at $\kappa$ every pair of edges is allowed for $D_\kappa$. We first determine the possible distributions of $D_\kappa$. Let the four edges at $\kappa$ be $1,2,3,4$ and let $\rho_{ij}=\Pr[D_\kappa=\{i,j\}]$. Each single edge has probability $\frac16$, and each edge lies in $D$ with probability $\frac13$. So for each $i$ the three numbers $\rho_{ij}$ add up to $\frac16$. Adding the equations for $1$ and $2$ and subtracting those for $3$ and $4$ gives $\rho_{12}=\rho_{34}$. In the same way $\rho_{13}=\rho_{24}$ and $\rho_{14}=\rho_{23}$. The trace law is therefore determined by the point
\[
 (6\rho_{12},\,6\rho_{13},\,6\rho_{14})\in\Lambda:=\{\tau\in\R^3_{\ge0}:\tau_1+\tau_2+\tau_3=1\},
\]
and distinct points give distinct trace laws. Let $\Lambda_1\subseteq\Lambda$ be the set of points that occur. The laws in question form a polytope, so $\Lambda_1$ is compact and convex. Since $K_1$ is balanced, there is a balanced law for each of the three possible marks at $\kappa$. For the mark $\{12\,|\,34\}$ the pairs $12$ and $34$ do not cross, so this law gives a point with $\tau_1=0$. Hence $\Lambda_1$ meets all three sides of $\Lambda$. The same is true for the set $\Lambda_2$ defined by $K/X$. By \cref{lem:triangle} there is a point in $\Lambda_1\cap\Lambda_2$ (\cref{fig:triangle}).

Take laws on both sides with this common trace law, draw the trace, and draw the two sides conditioned on it. One or two of the four cut edges are omitted, so two or three survive, and \cref{lem:splice} gives (B1). Every vertex of $K$ sees its four edges on its own side. So (B2) and (B3) are inherited, and (B4) holds because it holds on each side.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\coordinate (A) at (0,0); \coordinate (B) at (4.4,0); \coordinate (C) at (2.2,3.2);
\draw[thick] (A)--(B)--(C)--cycle;
\draw[fill=gray!25] (1.0,0)--(2.3,0)--($(B)!0.62!(C)$)--($(A)!0.72!(C)$)--cycle;
\draw[densely dashed,thick] ($(A)!0.3!(C)$)--($(B)!0.35!(C)$)--(3.3,0)--cycle;
\node[below] at (2.2,-0.05){$\tau_1=0$}; \node[left] at (1.0,1.85){$\tau_2=0$}; \node[right] at (3.45,1.85){$\tau_3=0$};
\node at (2.05,1.75){$\Lambda_1$}; \node at (3.0,0.45){$\Lambda_2$};
\end{tikzpicture}
\caption{The triangle of trace laws at a 4-edge cut. Each possible mark at the contracted vertex forces a point on one side.}\label{fig:triangle}
\end{figure}

The role of (B3) is to make the space of trace laws two-dimensional. With (B4) alone we could not guarantee a common point, and outcomes in which all four cut edges survive need not splice.

\begin{proposition}\label{prop:balanced}
The following graphs are balanced:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every atom on at most nine vertices,
\item four parallel edges on two vertices, and the doubled triangle,
\item the rings $C_m[\overline{K_2}]$ with $m\ge6$,
\item every bipartite atom in which every cut with cycles on both shores has at least $16$ edges.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{thm:compose}]
Combine \cref{lem:lift,thm:glue,prop:balanced}. If $K$ has two vertices, it is covered by (b). The bound on the cost is $c(U)+\frac23c(M)=\frac43c^\top x-\frac13c(U)$.
\end{proof}

We prove \cref{prop:balanced} in the next three subsections.

\subsection{Two and three vertices, and atoms on at most nine vertices}\label{sec:small}

\paragraph{Two vertices.} Both vertices see the same four edges, with marks $\mu_1$ and $\mu_2$. Choose a partition of the four edges into two pairs that differs from $\mu_1$ and $\mu_2$. Both of its pairs cross in $\mu_1$ and in $\mu_2$. Let $D$ be each of these two pairs and each of the four single edges with probability $\frac16$.

\paragraph{The doubled triangle.} Choose a vertex $v$ uniformly at random. Let $v',v''$ be the other two vertices. Among the pairs consisting of one $vv'$-edge and one $vv''$-edge, choose uniformly one that crosses at $v$. If the mark at $v$ separates the two bundles, all four pairs cross. Otherwise exactly two do, and these two are disjoint. In both cases each of the four edges at $v$ is chosen with probability $\frac12$, given $v$. What remains is one $vv'$-edge, one $vv''$-edge and both $v'v''$-edges, a triangle with one doubled edge, which is 2EC. We have $|D_v|=2$, a crossing pair, and $|D_{v'}|=|D_{v''}|=1$. An edge $vv'$ is omitted alone at $v'$ exactly when $v$ was chosen and the edge was selected, which has probability $\frac16$. It is omitted in total with probability $\frac13\cdot\frac12+\frac13\cdot\frac12=\frac13$.

\paragraph{Five to nine vertices.} There are $1,1,2,5,14$ atoms on $5,6,7,8,9$ vertices. Up to isomorphism they have $7$, $38$, $278$, $3{,}395$ and $53{,}922$ markings. For each of these $57{,}640$ marked atoms the accompanying archive contains a balanced law with rational probabilities. The verification is exact and elementary. For each law the program tests (B1) to (B4) on every outcome. Completeness is checked separately. All simple 4-regular graphs on at most nine vertices are generated, those with a nontrivial 4-edge cut are discarded, all $3^{|V|}$ markings are sorted into orbits under the automorphism group, the number of orbits is compared with the orbit-counting lemma, and the orbits are matched with the archived laws. \Cref{app:verify} describes the files. A second family of $5{,}107$ laws is indexed by pairs of a cubic graph and a perfect matching whose contraction gives an atom on at most eight vertices. It covers the same marked atoms again, some of them several times, so the archive contains $62{,}747$ laws in total.

\subsection{Marked rings}\label{sec:rings}

Let $m\ge6$. The ring $C_m[\overline{K_2}]$ has the vertices $(j,i)$ with $j\in\Z_m$ and $i\in\{0,1\}$. The vertices with the same $j$ form a \emph{layer}. The four edges $(j,i)(j+1,i')$ form the \emph{seam} $j$. All arithmetic with $i$ is modulo two and written $\oplus$.

\begin{lemma}\label{lem:rings}
Every marked ring $C_m[\overline{K_2}]$ with $m\ge6$ has a balanced law.
\end{lemma}

The law omits from every seam either one edge, and we then call the seam \emph{single}, or a perfect matching $\{(j,i)(j+1,i\oplus\beta):i=0,1\}$ given by a bit $\beta$, and we then call the seam \emph{double}.

\paragraph{Encoding the marks.} At a vertex $(j,i)$, call the edge to $(j-1,i')$ its left port $i'$ and the edge to $(j+1,i')$ its right port $i'$. There is a bit $\alpha$ such that for both values of $i'$ the left port $i'$ and the right port $i'\oplus\alpha$ belong to different blocks. If the two left ports form a block, both bits work. Otherwise the blocks have the form $\{\text{left }i',\text{right }i'\oplus\alpha'\}$ and $\alpha=1\oplus\alpha'$ works. Choose such a bit $\alpha_j(i)$ for every vertex and let $h_j(i)=i\oplus\alpha_j(i)$. The function $h_j:\{0,1\}\to\{0,1\}$ is constant or a permutation. We call the layer \emph{constant} or \emph{permuting} accordingly. No two consecutive seams are double. We require the following \emph{layer rules}.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item If the seams on both sides of a layer are single, their omitted edges end at different vertices of the layer.
\item If seam $j-1$ is double with bit $\beta$, and the single edge omitted from seam $j$ is $(j,i)(j+1,i')$, then $i'=\beta\oplus h_j(i)$.
\item If seam $j$ is double with bit $\beta$, and the single edge omitted from seam $j-1$ is $(j-1,i')(j,i)$, then $i'=\beta\oplus h_j(i)$.
\end{enumerate}
In (R2), the vertex $(j,i)$ loses its left port $i\oplus\beta$ and its right port $i'=i\oplus\beta\oplus\alpha_j(i)$, which is a crossing pair. The same holds in (R3). Thus the rules imply (B2). They also imply (B1).

\begin{proof}[Proof of \textup{(B1)}]
Every seam retains a perfect matching between its layers. Let $S$ be a shore. If no layer is split by $S$, at least two seams join a layer in $S$ to a layer outside $S$, and each retains two edges. If some layers are split and others are not, there are two seams that join a split layer to one that is not split, and the retained matching has an edge of the cut in each. If all layers are split, exactly two of the four edges of every seam lie in $\delta(S)$. A single seam retains at least one of them, and there are at least $m/2\ge3$ single seams.
\end{proof}

\paragraph{Marginals.} Suppose that every seam is double with probability $\frac13$, and that conditioned on the set of double seams the following holds: the bit of each double seam is fair, the edge omitted from each single seam is uniform among its four edges, and for a double seam next to a single seam, the bit of the double seam is independent of the vertex of the common layer that meets the omitted single edge. Then (B3) and (B4) hold. An edge is omitted with probability $\frac13\cdot\frac12+\frac23\cdot\frac14=\frac13$. Let $v$ be a vertex and $e$ one of its right ports, in seam $j$. The types of the seams $(j-1,j)$ are (double, single), (single, double), (single, single) with probability $\frac13$ each. In the first case $D_v=\{e\}$ is impossible, since the double seam omits an edge at $v$. In the second case it means that the bit selects $e$ and that the single edge avoids $v$, which has probability $\frac14$. In the third case it means that $e$ is omitted, by (R1), which has probability $\frac14$. Hence $\Pr[D_v=\{e\}]=\frac16$. Left ports are symmetric.

\paragraph{Gaps.} Consider two consecutive double seams with bits $\beta$ and $\gamma$, separated by $s\ge1$ single seams. Denote the omitted single edges by $(i_1,k_1),\dots,(i_s,k_s)$, giving the ends in the earlier and in the later layer. Let $h$ and $g$ be the functions of the first and the last layer of the gap. The rules require
\[
  k_1=\beta\oplus h(i_1),\qquad i_s=\gamma\oplus g(k_s),\qquad i_{l+1}=1\oplus k_l\quad(1\le l<s).
\]
We fill the gap as follows.
\begin{itemize}
\item $s=1$. Let $i_1,k_1$ be independent fair bits. This determines $\beta$ and $\gamma$. If $h$ or $g$ is constant, then $\beta$ and $\gamma$ are independent.
\item $s=2$. Let $\beta,i_1,k_2$ be independent fair bits. This determines $k_1$, $i_2$ and $\gamma$.
\item $s\ge3$. Let $\beta,\gamma$ be independent fair bits, let $i_1$, $k_s$ and $k_2,\dots,k_{s-2}$ be further independent fair bits, and determine the others.
\end{itemize}
In all cases $\beta$ and $\gamma$ are fair, $\beta$ is independent of $i_1$, $\gamma$ is independent of $k_s$, and each pair $(i_l,k_l)$ is uniform. For $s=1$ and $s=2$ this is immediate. For $s=3$ the middle pair is $(1\oplus k_1,1\oplus i_3)$, and $k_1$ and $i_3$ depend on disjoint sets of the independent bits.

We call a gap \emph{free} if these properties can be achieved for \emph{every} joint distribution of $(\beta,\gamma)$ with fair marginals. A gap is free in the following cases.
\begin{itemize}
\item $s\ge4$. The construction above works, since no pair $(i_l,k_l)$ involves both $\beta$ and $\gamma$.
\item $s=3$ and $h$ or $g$ is a permutation. If $h$ is a permutation, then $k_1=\beta\oplus h(i_1)$ is fair given $\beta$, $\gamma$ and $k_3$. So the middle pair is still uniform. The other case is symmetric.
\item $s=2$ and both $h$ and $g$ are permutations. Draw $(\beta,\gamma)$, then an independent fair bit $i_1$, and solve for $k_1,i_2,k_2$. Here $k_1$ is fair and independent of $(\beta,\gamma)$, and $k_2=g^{-1}(1\oplus k_1\oplus\gamma)$. All required properties follow.
\end{itemize}
We call a gap \emph{split} if $s=1$ and $h$ or $g$ is constant. In a split gap $\beta$ and $\gamma$ are independent.

\begin{lemma}\label{lem:closing}
A cyclic pattern of double and single seams without consecutive double seams can be filled with all required properties if it has no double seam, or if it has a free gap, or if it has at least two split gaps.
\end{lemma}
\begin{proof}
Without double seams, let $k_j$ be independent fair bits and $i_{j+1}=1\oplus k_j$ around the ring. Otherwise choose a free gap, or a split gap if there is no free one, and leave it for last. Start with a fair bit at the double seam that follows it and fill the other gaps one after the other, each conditioned only on the bit at its beginning. The bits of successive double seams then form a Markov chain with fair marginals. If there is only one double seam, nothing is filled in this step, and the only gap has $s=m-1\ge5$ and is free. If the last gap is free, fill it with the joint distribution of its two bits that has arisen. If it is split, there is another split gap among those already filled. Its two bits are independent, and by the Markov property so are the two bits of the last gap, and the law for $s=1$ applies.
\end{proof}

\paragraph{Patterns.} It remains to choose a random pattern in which every seam is double with probability $\frac13$ and every pattern that occurs satisfies \cref{lem:closing}. The gap between double seams $j$ and $j+s+1$ has the first layer $j+1$ and the last layer $j+s+1$.

\emph{Case 1: $m$ is even and there are two constant layers that are not adjacent.} Take all even seams double, all odd seams double, or no seam double, with probability $\frac13$ each. In the first two patterns all gaps have $s=1$, and their pairs of layers partition the ring into adjacent pairs. The two constant layers lie in different pairs, so there are two split gaps.

\emph{Case 2: $m$ is even and Case 1 does not apply, or $m\ge9$ is odd.} Let $k$ be $\lfloor m/3\rfloor$ or $\lceil m/3\rceil$ with expected value $m/3$, and let the double seams be $j,j+2,\dots,j+2k-2$ with uniformly random $j$. Then each seam is double with probability $\frac13$. The last gap has $s=m-2k+1$ single seams. For odd $m\ge9$ we have $s\ge4$, and for even $m$ we have $s\ge3$. If $s\ge4$ the gap is free. If $s=3$, its first and last layer are not adjacent, so they are not both constant, and the gap is free as well.

\emph{Case 3: $m=7$.} Use the three patterns $\{0,2,4\}$, $\{1,6\}$, $\{3,5\}$ of double seams, all shifted by the same number $j$, with probability $\frac13$ each. Every seam is double in exactly one of them. The second and the third pattern have a gap with $s=4$. For $j=0$ the first pattern has two gaps with $s=1$, with layers $\{1,2\}$ and $\{3,4\}$, and a gap with $s=2$ whose first and last layers are $5$ and $0$. If there are two permuting layers at distance two, choose $j$ such that they play the roles of $5$ and $0$. The gap with $s=2$ is then free. Otherwise the permuting layers are pairwise not at distance two. The graph joining layers at distance two is a 7-cycle, so there are at most three permuting layers, and at most one pair of them is adjacent. This pair equals $\{1,2\}+j$ or $\{3,4\}+j$ for at most two values of $j$. For any other $j$ both gaps with $s=1$ are split. This completes the proof of \cref{lem:rings}. \qed

\begin{remark}
For $m\ge6$ the ring is an atom, and the smallest cut with cycles on both shores has eight edges. A cut that splits no layer has at least two changes with four edges each. Consider a cut that splits some layers. A maximal run of $\ell$ consecutive split layers accounts for $2(\ell+1)$ cut edges, unless all layers are split, which gives $2m$ edges. If there is only one run and unsplit layers occur on both sides, an additional seam between opposite unsplit layers contributes four edges. Two runs already account for at least eight. A single run with $\ell=1$ and all other layers on one side is the cut around one vertex. So the nontrivial cuts with fewer than eight edges come from one run with $\ell=2$ and have six edges, and one shore consists of two vertices in adjacent layers. Two consecutive full layers give a cut of size eight.
\end{remark}

\subsection{Bipartite atoms of high cyclic connectivity}\label{sec:bipartite}

The \emph{cyclic edge-connectivity} $\lambda$ of $K$ is the minimum size of a cut with a cycle on each shore, and $\infty$ if there is no such cut. Let $K$ be a simple bipartite 4-regular graph with $\lambda\ge16$ and let $\mu$ be a marking. Such a graph is an atom. Indeed, a shore with $s\ge2$ vertices that induces a forest has boundary at least $4s-2(s-1)\ge6$.

\paragraph{Two factors.} Walk through $K$ along the blocks: enter a vertex by an edge and leave it by the other edge of the same block. This partitions $E(K)$ into closed trails, which have even length because $K$ is bipartite. Colour the edges of each trail alternately. We obtain a partition $E(K)=A\cup B$ such that each of $A$ and $B$ contains exactly one edge of every block. So $A$ and $B$ are 2-factors, and the two edges of $B$ at a vertex form a crossing pair. Let $Q$ be the multigraph obtained from $K$ by contracting each cycle of $A$. Its edges are the elements of $B$, some of which may be loops.

\begin{lemma}\label{lem:connector}
Suppose there is a law on matchings $R\subseteq B$ of $K$ that contains each edge of $B$ with probability $\frac13$ and such that $R$ is a 2EC spanning subgraph of $Q$, and that the same holds with $A$ and $B$ exchanged. Then $(K,\mu)$ has a balanced law.
\end{lemma}
\begin{proof}
Exchange $A$ and $B$ with probability $\frac12$, and let $D=B\setminus R$. The graph $K-D$ has the edge set $A\cup R$. A cut that splits a cycle of $A$ contains two of its edges, and any other cut is a cut of $Q$. This gives (B1). At a vertex with $B$-edges $e,f$, the set $D_v$ is $\{e\}$ if $f\in R$, $\{f\}$ if $e\in R$, and $\{e,f\}$ otherwise. Both edges cannot be in $R$. Each of these events has probability $\frac13$. This gives (B2). The fair choice yields $\Pr[D_v=\{e\}]=\frac12\cdot\frac13$ and $\Pr[e\in D]=\frac12\cdot\frac23$.
\end{proof}

If $Q$ has one vertex, there is no condition on connectivity. We may start with $R=\emptyset$ and use the last step below. Let $Q$ have at least two vertices. A shore of $Q$ is a union of cycles of $A$, so every cut of $Q$ has at least $16$ edges. For a partition of $V(Q)$ into $k\ge2$ parts, at least $\frac12\cdot16k\ge8(k-1)$ edges run between different parts. By the theorem of Nash-Williams and Tutte \cite{NashWilliams,Tutte}, $Q$ contains eight edge-disjoint spanning trees $T_1,\dots,T_8$. Let $E_0$ be the union of their edge sets.

\paragraph{Fractional colouring.} Let $\mathcal M$ be the matroid on $E_0$ whose independent sets are the unions of two forests of $Q$. Its rank is $\varrho=2(|V(Q)|-1)$, the sets $T_1\cup T_2,\dots,T_7\cup T_8$ are bases, and $|E_0|=4\varrho$. Let $\Gamma$ be the graph on $E_0$ in which two edges are adjacent if they share a vertex in $K$. Since $B$ is a 2-factor, $\Gamma$ has maximum degree at most two. We use the fractional version of the $2\Delta$ theorem of Aharoni and Berger \cite[Theorem 13.6]{AharoniBerger}. \emph{If a matroid on the vertex set of a graph with maximum degree at most $\Delta$ can be partitioned into $2\Delta$ independent sets, then there are nonnegative numbers $\omega_I$ with sum $2\Delta$, on sets $I$ that are independent in the matroid and in the graph, such that every element is covered with total weight at least one.} (If the theorem is stated for graphs whose maximum degree equals $\Delta$, add a disjoint star with $\Delta$ edges whose vertices are free elements of the matroid, and restrict the result.) With $\Delta=2$ we get
\[
 4\varrho=|E_0|\le\sum_I\omega_I|I|\le\varrho\sum_I\omega_I=4\varrho .
\]
So equality holds throughout. Every $I$ with $\omega_I>0$ is a basis of $\mathcal M$ and a matching of $K$, and every element of $E_0$ is covered exactly once. The numbers $\omega_I/4$ form a law on matchings $R$ that contain two edge-disjoint spanning trees of $Q$. Hence $R$ is 2EC in $Q$, and each edge of $B$ belongs to $R$ with probability $\frac14$ or $0$.

\paragraph{Exact thirds.} Let $e\in B$ belong to $R$ with probability $p<\frac13$, while all edges of $B$ have probability at most $\frac13$. With probability at least $1-p-\frac23=\frac13-p$, neither $e$ nor one of the two edges of $B$ that share a vertex with $e$ belongs to $R$. Add $e$ to $R$ on a part of this event of probability $\frac13-p$. Then $R$ remains a matching, and no other probability changes. Doing this once for each edge of $B$ gives the law required by \cref{lem:connector}. The same argument applies with $A$ and $B$ exchanged. This proves \cref{prop:balanced}(d) and completes the proof of \cref{thm:compose}. \qed

\begin{remark}
The fractional colouring step cannot in general use three colours merely because the conflict graph has even cycles. On a single $C_4$, take the partition matroid with the two opposite pairs as blocks of capacity one. Each pair of vertices conflicts either in the graph or in the matroid, so every common independent set has size at most one. Fractional coverage needs weight four. This example leaves open what is possible for the union of two forest matroids above.
\end{remark}

\begin{remark}
Class (d) is not empty. The incidence graph of the points and lines of the symplectic generalized quadrangle of order three is bipartite and 4-regular with 80 vertices and girth eight. Its adjacency eigenvalues other than $\pm4$ have absolute value at most $\sqrt6$, so a shore with $s\le40$ vertices has boundary at least $(4-\sqrt6)s(1-\frac s{80})$, which exceeds $16$ for $s\ge13$. If a shore with $s\le12$ vertices contains a cycle, let $g\ge8$ be the length of a shortest one. Each of the other $s-g\le4$ vertices has at most one neighbour on it, and they induce a forest. So the shore spans at most $g+2(s-g)$ edges and has boundary at least $4s-2g-4(s-g)=2g\ge16$.
\end{remark}

\subsection{Two extensions}\label{sec:extensions}

\paragraph{Higher degrees.} Call a feasible half-integral point \emph{even} if every vertex is incident with an even number of half edges. The next proposition reduces even points to subtour points.

\begin{proposition}\label{prop:even}
Let $x$ be an even half-integral point. By repeatedly applying the following two operations one obtains a half-integral subtour point $x'$ on a loopless multigraph.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If a vertex $v$ has at least two half edges and $x(\delta(v))>2$, move two half edges from $v$ to a new vertex $v'$ and add a unit edge $vv'$.
\item If a vertex $v$ has only unit edges, and $k\ge3$ of them, replace $v$ by a cycle of $k$ new half edges and attach the unit edges in an order as in \cref{lem:expand}, where each component of the graph without $v$ provides at least two edges.
\end{enumerate}
If the graph $K$ of $x'$ has at least two vertices and all its pieces are balanced, then there is a law on simple 2EC spanning subgraphs of the support of $x$ containing every unit edge, and every half edge with probability $\frac23$.
\end{proposition}
\begin{proof}
Operation (i). A new cut separates $v'$ from $v$. Let $S\cup\{v'\}$ be its shore with $v\notin S$. If $S=\emptyset$, the cut has value two. If $S$ contains all other vertices, then the cut has value $x(\delta(v))-1+1\ge2$. Otherwise let $k$ of the two moved edges lead to $S$. The cut has value $x(\delta(S))-\frac k2+\frac{2-k}2+1\ge2+2-k\ge2$. The number of half edges at $v$ drops by two and $v'$ has one unit edge and two half edges.

Operation (ii). A cut that does not split the new cycle is an old cut. If it contains four of its edges, it has value at least two. Suppose it contains exactly two. Every vertex is still incident with an even number of half edges, so the number of half edges in the cut is even. If the cut contained nothing else, the edges at $v$ belonging to a proper nonempty set of components would occupy an interval. The order excludes this, as in \cref{lem:expand}. So the cut contains a unit edge or two more half edges, and its value is at least two.

After finitely many steps every vertex has two unit edges, one unit edge and two half edges, or four half edges. For the last statement, apply \cref{thm:glue} to $K$. The proof of \cref{lem:lift} shows that the resulting graphs are 2EC. The assumption that the input is simple was used there only to show that $K$ has more than one vertex. As before, a cycle of unit edges, possibly of length two, would be the whole graph. Contracting the new unit edges and the new cycles returns to the support of $x$ and preserves 2-edge-connectivity.
\end{proof}

The graph $K$ in \cref{prop:even} depends on the choices made in the two operations. One choice for which all pieces are balanced is enough. Two-vertex-connectivity is not claimed for even points, since vertices of large degree can be cut vertices of the support.

\paragraph{Line graphs.} Let $J$ be a connected bridgeless simple cubic graph. The line graph $L(J)$ is 4-regular, and the edges at a vertex $uv$ of $L(J)$ split naturally into the two edges of the triangle of $u$ and the two of the triangle of $v$. A cut of $L(J)$ is a partition of $E(J)$ into two classes and has two edges for every vertex of $J$ at which both classes meet. If there were only one such vertex, one class would contain exactly one of its edges, and this edge would be a bridge. So all cuts have at least four edges. For the \emph{natural} marking there is a balanced law. By Edmonds' theorem \cite{Edmonds} there is a law on perfect matchings $P$ of $J$ containing each edge with probability $\frac13$. Orient each cycle of $J-P$ in one of its two directions by a fair coin. If $f(u)$ is the edge leaving $u$, omit in the triangle of $u$ the edge that does not contain $f(u)$ as an end. An edge of $L(J)$ in the triangle of $u$ is omitted with probability $\frac23\cdot\frac12=\frac13$. At a vertex $uv\in P$ one edge is omitted in each of the two triangles. At a vertex $uv\notin P$ exactly one of $f(u),f(v)$ equals $uv$, and one edge is omitted. A given edge $\{uv,uw\}$ is the only one omitted at $uv$ exactly if $uw\in P$ and $uv$ is directed towards $u$, which has probability $\frac16$. Every triangle retains a path through its three vertices, and since $J-u$ is connected (a cut vertex of a cubic graph is incident with a bridge), the triangles of the other vertices connect the three edges at $u$ without using the triangle of $u$. So every retained edge lies on a cycle and (B1) holds. By \cref{lem:lift}, this gives factor $\frac43$ for the point obtained from $J$ by replacing each vertex with a triangle of half edges and giving the original edges value one. We do not know a balanced law for every marking of $L(J)$. Therefore line graphs are \emph{not} listed in \cref{prop:balanced}, and \cref{thm:glue} does not apply to them.

\section{Evidence, open problems, and declarations}\label{sec:evidence}

\subsection{Conjectures}

\begin{conjecture}[de Azevedo {\cite[Conjecture 36]{Azevedo}}]\label{conj:T}
For every half-integral point $x$ of \eqref{eq:lp} there are three simple 2-edge-connected spanning subgraphs $H_1,H_2,H_3$ of its support with $\frac13(\chi^{H_1}+\chi^{H_2}+\chi^{H_3})\le\frac43x$.
\end{conjecture}

The weaker statement that some law always contains $U$ and uses each half edge with probability at most $\frac23$ would already give the factor $\frac43$ for all half-integral points, and by \cref{prop:prism} nothing smaller is possible. It would also improve the bound of \cref{cor:hk} on the integrality gap to $2-\frac2{4\Mc+3}$, and the approximation factor as well if the subgraphs could be found in polynomial time. For half-integral subtour points, \cref{thm:glue} reduces the weaker statement to the question whether every atom is balanced. The case of odd half-degrees needs a different idea, since parity is what makes the space of trace laws a triangle.

\begin{conjecture}\label{conj:cubic}
Every 3-edge-connected cubic multigraph $G$ satisfies $p^*(G)\le\frac{11}{15}$.
\end{conjecture}

Equality holds for the Petersen graph. By \eqref{eq:maxcut} it suffices to consider atoms, and a cover at $\frac{11}{15}$ would give the uniform bound $\frac{22}{15}$ through \cref{cor:uniform}.

\subsection{Computational evidence}

\begin{table}[t]
\centering\small
\caption{Computations. ``Exact'' means rational certificates verified without floating-point arithmetic.}\label{tab:evidence}
\begin{tabular}{@{}L{5.1cm}L{3.0cm}L{3.6cm}L{3.3cm}@{}}
\toprule
Instances & Number & Finding & Type \\
\midrule
Balanced laws for atoms on 5 to 9 vertices & 62{,}747 laws, 57{,}640 marked atoms & all marked atoms are balanced & exact, used in \cref{thm:compose} \\
\addlinespace[2.5pt]
Rounding problems at half-integral points on at most 10 vertices, and 4-regular atoms on at most 12 & 1{,}149{,}379 linear programs & largest value $4/3$ among problems without boundary conditions & exact \\
\addlinespace[2.5pt]
Half-integral points on 11 to 20 vertices from 12 families & 13{,}904 & largest value $4/3$ & numerical \\
\addlinespace[2.5pt]
3-edge-connected simple cubic graphs on at most 18 vertices & 33{,}715 & largest $p^*$ is $11/15$ & exact up to 16 vertices, numerical at 18 \\
\addlinespace[2.5pt]
Cyclically 4-edge-connected snarks: all on at most 24 vertices, those of girth at least 5 on 26 vertices & 475 & $11/15$ (Petersen), all others at most $12/17$ & 350 exact, 125 numerical \\
\addlinespace[2.5pt]
Exchange steps on cubic atoms with a free edge cover, 14 to 24 vertices & 3{,}600 & a step with ratio $3$ always exists & exact \\
\addlinespace[2.5pt]
Algorithm of \cref{sec:algo} & 249 priced inputs & saving at least $\frac{22}{85}c(M)$ in all $249$ & exact \\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:evidence} has one row per study. Some remarks on its scope follow.

The second row includes the enumerated fractional extreme points with half-integral coordinates of \eqref{eq:lp} on at most ten vertices, up to isomorphism and after contracting 2-edge-connected blocks of unit edges (28{,}638 points), all half-integral subtour points on at most ten vertices, and the 1{,}653 atoms of \cref{sec:compose} on at most twelve vertices. The programs test the weaker statement after \cref{conj:T}, not the three-subgraph form. Most of the linear programs prescribe in addition which edges are used at a chosen vertex. Those can have larger values, so the bound $\frac43$ refers only to the problems without such a condition. The points in the third row were generated from Petersen-like and other cubic graphs, nested tight cuts, random objective functions, and local mutations of extremal examples. Numerical entries use floating-point laws or prices and do not certify exact bounds. For cubic graphs on 18 vertices, the largest numerical upper bound for an atom not certified exactly was below $0.695$, well below $\frac{11}{15}$. The exchange steps in the sixth row delete one or two half edges and raise others to one. They satisfy the analogue of \eqref{eq:move} with $r=3$. The last row reruns the new oracle on earlier inputs. Separate tests on two-defect atoms exercise the two blocked choices in \cref{sec:rounding} under both blocking conditions, with $768$ exact checks in total. Beyond the certified atoms, no computation is used in a proof.

\begin{remark}[Points without nontrivial tight cuts]\label{rem:tightfree}
Suppose $M\ne\emptyset$ and every cut with at least two vertices on both sides has value at least $\frac52$. Delete a uniformly random half edge $uv$, and at each of the two ends whose degree constraint is tight raise another random half edge to one. The new point is feasible, and every half edge is raised with at most twice the probability with which it is deleted. If this step could be repeated, it would prove the factor $\frac43$. It cannot be repeated in this form, because it can lower a nontrivial cut from value $\frac52$ to $2$, and then the hypothesis fails. For example, start with $x\equiv\frac12$ on $K_5$ with vertices $1,\dots,5$. Delete $12$ and raise $13$ and $24$, then delete $35$ and raise $45$. Now $\{1,3\}$ is a nontrivial shore of value two. We do not know a proof of $\frac43$ for this class when unit edges are present. Without unit edges it is contained in \cref{thm:nounits}.
\end{remark}

\subsection{Further questions}

\begin{enumerate}
\item Is there a combinatorial polynomial-time sampler for a law of rate $22/85$ for the inputs of \cref{thm:main}, without the ellipsoid method used in \cref{rem:meta}?
\item Does every cubic atom with at most two defects admit a law of rate $1/3$?
\item Which atoms on at least ten vertices outside the classes (c) and (d) of \cref{prop:balanced} are balanced?
\end{enumerate}

\subsection{Declarations and provenance}\label{sec:declarations}

The author is an independent researcher, with no external funding or competing interests. Archival record: \href{https://doi.org/10.5281/zenodo.25736458}{doi:10.5281/zenodo.25736458} (CC BY 4.0).

The author used large language models to find and draft proofs, write programs, search the literature and edit the manuscript. The finite claims used in proofs were checked by separate deterministic programs in exact integer and rational arithmetic, and the files are listed with SHA-256 checksums (\cref{app:verify}). \Cref{thm:main,thm:cubic} are proved in the text and do not depend on these programs. The manuscript has not been peer reviewed. The author is responsible for its content.

\paragraph{Formal verification.}
The full $126/85 < 3/2$ rounding and exact $22/85$ omission-law theorems (in \src{BelowThreeHalves}), the earlier $3/2$ theorem (\src{HalfIntegral}), and a pure-Mathlib \src{SimpleGraph} wrapper using \src{SimpleGraph.Connected} and \src{SimpleGraph.IsBridge} (\src{SimpleGraphBridge}) are machine-checked in Lean v4.37.0 in \src{lean/} under the namespace \src{CrownJewels}. The development has zero \src{sorry}, passes \src{leanchecker} (exit code~0), and uses only \src{propext}, \src{Classical.choice} and \src{Quot.sound}. The running time and the external estimates in \cref{cor:hk} are not formalized.

\paragraph{Sources.} \Cref{cor:hk} relies on three lemmas of \cite{HK}. The value $\frac53$ is Theorem 20 of \cite{Azevedo}. The fact that the essential 3-edge cuts are nested after one suppression (\cref{lem:chain}) was also used by Aharodni \cite{Aharodni} in work on removable matchings. Two of the cited works, \cite{Vogl} and \cite{KurzTSP}, are identified by their number on the preprint server Hexagon. These numbers are not arXiv identifiers.

\bibliographystyle{plainurl}
\bibliography{references}
\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\section{Case tables for Section 4}\label{app:tables}

\subsection{Atoms on at most eight vertices}\label{app:small}

An atom on six or more vertices is triangle-free. \Cref{tab:small} lists all atoms on at most eight vertices.

\begin{table}[ht]
\centering\small
\caption{Atoms on at most eight vertices and the loads of explicit laws.}\label{tab:small}
\begin{tabular}{@{}lll@{}}
\toprule
Atom & Law & Maximum load \\
\midrule
Triple edge & uniform over the three pairs of edges & $2/3$ \\
$K_4$ & uniform over the three Hamilton cycles & $2/3$ \\
$K_{3,3}$ & uniform over the six Hamilton cycles & $6/9=2/3$ \\
Cube & uniform over the images of a Hamilton cycle under automorphisms & $8/12=2/3$ \\
Wagner graph & \cref{tab:wagner} & $7/10$ \\
\bottomrule
\end{tabular}
\end{table}

The list is complete. A cubic graph on six vertices without triangles is $K_{3,3}$. On eight vertices, a cubic graph of girth at least five would need ten vertices, so there is a square $Q$. It has no chord and $\bd(Q)=4$. The other four vertices span $12-4-4=4$ edges without a triangle, so they form a second square, and the four edges between the squares are a perfect matching. This matching defines a bijection between two 4-cycles. Up to symmetries of both cycles there are two bijections, an isomorphism and an isomorphism followed by a transposition of two adjacent vertices. The first gives the cube. The second gives the Wagner graph. We take the squares $0\,4\,1\,5$ and $2\,6\,3\,7$, joined by the edges $03,16,25,47$, so that
\[
 E=\{03,\,04,\,14,\,05,\,15,\,25,\,16,\,26,\,36,\,27,\,37,\,47\}.
\]

\begin{table}[ht]
\centering\small
\caption{A law on the Wagner graph. Each edge is omitted with probability exactly $\frac3{10}$.}\label{tab:wagner}
\begin{tabular}{@{}lc@{\qquad\qquad}lc@{}}
\toprule
Omitted edges & Probability & Omitted edges & Probability \\
\midrule
$14, 25, 36$ & $1/10$ & $04, 25, 16, 37$ & $2/10$ \\
$03, 14, 27$ & $1/10$ & $14, 05, 26, 37$ & $1/10$ \\
$05, 16, 27$ & $1/10$ & $03, 15, 26, 47$ & $2/10$ \\
$04, 15, 36, 27$ & $1/10$ & $05, 36, 47$ & $1/10$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of the charging lemma}\label{app:charge}
\begingroup\small

We prove \cref{lem:charge}. Recall that $c=1+\frac r6$, that every exceptional edge lies on a common square with each adjacent edge, and that two adjacent edges lie on at most one common square. \Cref{tab:charge} summarizes the cases for centers that are not flexible.

\begin{table}[ht]
\centering\small
\caption{Coefficients at a center $i$ with a unique good pairing. The third column bounds the sum of the two coefficients of a good pair when all weights $\pi_e(i)$ equal $\frac12$. An increase of one weight from $\frac12$ to $1-\zeta$ adds at most $(\frac12-\zeta)c$, once per pair.}\label{tab:charge}
\begin{tabular}{@{}L{3.9cm}L{4.6cm}L{4.5cm}L{2.2cm}@{}}
\toprule
Center & Good pair & Bound per pair & Correction \\
\midrule
$i\in B$ & two ordinary arms, $d_e\le2$ & $1+\frac r3$ & $-\frac r6$, total $c$ \\
\addlinespace[2.5pt]
$i\notin B$, no exceptional arm & two ordinary arms, $d_e\le1$ & $c$ & \\
\addlinespace[2.5pt]
$i\notin B$, exceptional arm in the pair & exceptional and ordinary arm & $\frac13+\frac12(1+\frac r3)=c-\frac16$ & \\
\addlinespace[2.5pt]
$i\notin B$, exceptional arm in the other pair & ordinary arm on the square through $i$, $d_e=0$, and an arm off it & $\frac12+\frac12(1+\frac r3)=c$ & \\

\bottomrule
\end{tabular}
\end{table}

\paragraph{Centers that are not flexible.} Let $i=xa$ have a unique good pairing, with numbers $\sigma_i$ equal to $\sigma'$ and $\sigma''$ on its two pairs, $\sigma'+\sigma''=t_i$. Both arms of a pair contribute multiples of the same number, and $\sigma',\sigma''>0$. So it suffices to bound the sum of the two coefficients in each pair. First let all weights be $\frac12$.

Suppose $i\in B$. All arms are ordinary, since $B$ is a matching, and $d_e\le2$. Each pair has coefficient at most $2\cdot\frac12(1+\frac{2r}6)=1+\frac r3$. The term $-\frac r6t_i$ reduces this to $c$. Let $e=xy$ be an arm of $i=xa$. The two centers of $e$ at $x$ are $i$ itself and the other arm $xb$, which is adjacent to $i$. Neither is flexible, so $\pi_e(i)=\frac12$ also after the modification.

Suppose $i\notin B$ and no arm of $i$ is exceptional. An arm $e$ can have exceptional neighbours only at its end away from $i$, so $d_e\le1$, and each pair has coefficient at most $2\cdot\frac12c=c$.

Suppose $i\notin B$ and some arm is exceptional. Then $i$ lies on exactly one square $Q$, and every exceptional arm belongs to $Q$. The two arms in $Q$ are opposite edges of a square, so they form a bad pair, and each good pair consists of one arm in $Q$ and one arm not in $Q$. A pair with an exceptional arm has a second arm that is ordinary, because it is not in $Q$. This gives $\frac13+\frac12(1+\frac r3)=c-\frac16$. If only one arm is exceptional, say $h$, consider the other arm $h'$ in $Q$. We claim $d_{h'}=0$. An exceptional edge $g$ adjacent to $h'$ lies on a common square with $h'$. Since $h'$ is ordinary, its only square is $Q$. So $g\in Q$, and $g$ is $i$ or the edge of $Q$ opposite to $i$. The first is excluded by assumption, and the second is adjacent to the exceptional edge $h$. This proves the claim, and the pair of $h'$ has coefficient at most $\frac12+\frac12(1+\frac r3)=c$.

Now consider the modified weights. The coefficient of an arm $e=xy$ at $i=xa$ increases only if $d_e>0$ and the other center $j$ at $x$ is flexible. Then $j$ lies on no square and is adjacent to no exceptional edge. So neither $i$ nor $j$ is exceptional, the exceptional neighbour of $e$ is at $y$, and $d_e=1$. The increase is $(\frac12-\zeta)c$. The square through $e$ and its exceptional neighbour does not contain $j$, so it contains $i$. If both arms $e$ and $f$ of a good pair at $i=xa$ had increased coefficients, then neither of the other centers at $x$ and $a$ would lie on a square. Every square through $i$ would contain both $e$ and $f$. There is one, so $\{e,f\}$ would be bad. Hence at most one coefficient per pair increases, and the total per pair is at most $c+(\frac12-\zeta)c=(\frac32-\zeta)c$.

\paragraph{Flexible centers.} Let $i=xa$ be flexible. It lies on no square. So it is not exceptional and has no exceptional arm, and every arm $e$ has $d_e\le1$. We claim that $\pi_e(i)=\zeta$ if $d_e=1$. Let $e=xy$ and $e'=xb$ be the arms at $x$. If $d_e=1$, the exceptional neighbour of $e$ is an edge at $y$. The square through both of them contains $i$ or $e'$, hence $e'$. So the other center $e'$ of $e$ at $x$ lies on a square and is not flexible, and $\pi_e(i)=\zeta$.

Let $e_1,e_2$ be the arms at $x$ and $f_1,f_2$ those at $a$. Since both pairings are good, the numbers $\sigma_i(e_k,f_l)/t_i$ form a matrix
\[
 \begin{pmatrix}\mu&\nu\\1-\nu&1-\mu\end{pmatrix},\qquad 0\le\mu,\nu\le1 .
\]
An arm with $d_e=0$ is charged at most $\frac12$ times the maximum of its row or column. An arm with $d_e=1$ is charged $c\zeta$ times the mean of its row or column, because its partner is chosen uniformly. The sum of these bounds is a convex function of $(\mu,\nu)$, so its maximum over the unit square is attained at one of the four corners. At each corner one line of the matrix, a row or a column, equals $(1,1)$, the parallel line equals $(0,0)$, and the two perpendicular lines have one entry $1$ and one entry $0$. The first is charged at most $\max(\frac12,c\zeta)=c\zeta$, the second nothing, and the last two at most $\max(\frac12,\frac{c\zeta}2)=\frac12$ each. The total is at most $1+c\zeta$.\qed
\endgroup

\clearpage
\section{Guide to the verification files}\label{app:verify}

The repository for the files is \url{https://github.com/jameskurz-personal/half-integral-2ecss}, archived at \href{https://doi.org/10.5281/zenodo.25736458}{doi:10.5281/zenodo.25736458}. The programs need Python 3.10 or later and only its standard library. One optional check needs a C++17 compiler. The command \src{./verify\_all.sh} checks the Python version and the checksums in \src{SHA256SUMS} and runs the tests described in \cref{tab:files}. This takes about a minute on a current laptop. Certificate checks use exact arithmetic. Random tests use fixed seeds.

\begin{table}[ht]
\centering\small
\caption{Programs in the directory \src{verifiers}.}\label{tab:files}
\begin{tabular}{@{}L{4.6cm}L{10.6cm}@{}}
\toprule
File & Content \\
\midrule
\src{rounding.py} & Deterministic $126/85$ algorithm of \cref{sec:algo} for a feasible half-integral input in JSON format \\
\addlinespace[2.5pt]
\src{verify\_126\_85.py} & Exact constants, \cref{cor:hk}, new solutions for 249 archived inputs and 768 blocked cases, including both directions of bonus transfer \\
\addlinespace[2.5pt]
\src{thm1\_law.py}, \src{thm1\_oracle.py}, \src{check\_thm1.py} & Earlier $1/4$ law and oracle with regression tests on 78 archived laws, 249 priced outputs and fresh random points \\
\addlinespace[2.5pt]
\src{check\_thm2\_constants.py} & The arithmetic of \cref{sec:cubic} and \cref{app:tables}, including $p_0$, the coefficients of \cref{tab:charge} and the law in \cref{tab:wagner} \\
\addlinespace[2.5pt]
\src{thm2\_sampler.py} & Tests of the $99/128$ sampler in \cref{sec:sampling}. A bounded numerical search proposes mixtures, checked exactly before sampling \\
\addlinespace[2.5pt]
\src{check\_cubic\_census.py} & Primal laws and dual prices for 4{,}872 cubic graphs, among them all 3{,}247 simple 3-edge-connected ones on at most 16 vertices \\
\addlinespace[2.5pt]
\src{check\_atom\_laws.py} & Conditions (B1) to (B4) for all 62{,}747 archived laws \\
\addlinespace[2.5pt]
\src{check\_atom\_classes.py} & Generation of all atoms on at most nine vertices, orbit counts of markings, and comparison with the archive \\
\addlinespace[2.5pt]
\src{check\_rings.py} & The law of \cref{lem:rings} for all $4^6$ choices of the layer functions at $m=6$ and samples for $7\le m\le10$ \\
\addlinespace[2.5pt]
\src{check\_small.py} & The hand constructions of \cref{sec:compose}: two vertices, doubled triangle, \cref{thm:nounits} on random multigraphs, line graphs, the prism, and the 80-vertex example \\
\addlinespace[2.5pt]
\src{check\_extreme\_points.py} & Exact laws for the 28{,}638 extreme points and 2{,}985 subtour points in the second row of \cref{tab:evidence}, with matching lower bounds on a sample \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Format of the atom laws.} A line of a file in \src{data/atoms} contains the number $2|V(K)|$, a list of edges $[u,v,k]$ of the graph in which each vertex of $K$ is replaced by an edge joining the two blocks of its mark, and a law. The entry $k$ is $2$ for these new edges and $1$ for the edges of $K$. A law is a list of pairs consisting of a bit mask and a probability. Bit $l$ of the mask refers to the $l$-th edge with $k=1$ and is set if this edge belongs to $D$. In this form (B1) and (B2) together say that the graph minus $D$ is 2EC and that each new edge has at least one omitted neighbour.

\paragraph{Lean 4 formalization.} The directory \src{lean/} holds the Lean v4.37.0 project (\src{lakefile.toml}, \src{lean-toolchain}, \src{lake-manifest.json}, \src{formalization.yaml}, \src{CrownJewels.lean}, \src{Audit.lean}, and sixteen modules in \src{CrownJewels/}). It machine-checks the full $126/85 < 3/2$ rounding and exact-law theorems, the $3/2$ theorem, and a pure-Mathlib \src{SimpleGraph} wrapper in terms of \src{SimpleGraph.Connected} and \src{SimpleGraph.IsBridge}, with zero \src{sorry}, \src{leanchecker} exit~0, and standard axioms only (\src{propext}, \src{Classical.choice}, \src{Quot.sound}).

\paragraph{Scope.} The archive verifies the finite claim in \cref{prop:balanced}(a) completely, including the enumeration. For the evidence in \cref{tab:evidence} it contains the certificates of the second row for the problems without boundary conditions at extreme points and subtour points on at most ten vertices, and those of the fourth row up to 16 vertices together with the non-3-edge-colourable graphs on 18 and 20 vertices. It does not prove again that the lists of extreme points and cubic graphs are complete. The rows marked numerical and the exchange steps are not part of the archive.

\end{document}